\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1.15in]{geometry}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Hh}{\mathcal H}
\newcommand{\Aa}{\mathcal A}
\newcommand{\Oo}{\mathcal O}

\newcommand{\KZ}{\operatorname{KZ}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}

\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\aKL}{\mathbf a}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\leL}{\leq_L}
\newcommand{\leR}{\leq_R}
\newcommand{\leLR}{\leq_{LR}}

\newcommand{\unit}{\mathbf 1}

\title[KL orders and alternating paths]{The Kazhdan--Lusztig order, recursive induction and alternating paths}
\author{Yifeng Zhang\\
School of Mathematical Sciences\\
South China Normal University\\
{\tt calvinz314159@gmail.com}}

\date{}

\begin{document}
\begin{abstract}
The two-sided Kazhdan--Lusztig preorder is generated by left and right multiplication in a Hecke algebra.
Geck proposed a recursive description of the induced order on irreducible characters by parabolic induction.
Using Tang's finite-type results, we prove Geck's conjecture for nonnegative weights and recover the order at an integral type $B$ wall from the adjacent chambers.
In type $B_n$ we determine the asymptotic alternating diameter $n$ and the maximum internal cell diameter $r+1$ at $b/a=r$ for $1\le r<n$, and give counterexamples to two-step factorization for unequal parameters.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Kazhdan and Lusztig \cite{KL} attached preorders to the basis of
a Hecke algebra indexed by the elements of a Coxeter group.
Multiplication on the left and on the right gives two directed
relations. Their reflexive transitive closures are the left and right
preorders, denoted by $\leL$ and $\leR$. Allowing both operations
gives the two-sided preorder $\leLR$. Mutual comparability defines
the corresponding cells. Lusztig's theory of unequal parameters
\cite{LusztigBook} connects their representations with families of
ordinary irreducible characters. For finite groups one can therefore
ask for the order on characters without first constructing the basis.

Geck \cite[Definition~2.10, Conjecture~2.12 and Proposition~3.4]{GeckOrder}
defined a recursive preorder $\preceq_L$ by parabolic induction,
truncation and sign reversal, and proved that
$\preceq_L\,\subseteq\,\leLR$. Here $L$ is a weight function, additive
on products for which Coxeter lengths add. The equal-parameter,
dihedral and exceptional cases are treated in \cite{GeckOrder}.
The remaining comparison in type $B$ can be studied using the
symbols of Geck and Iancu \cite{GISymbol}. Guilhot and Jacon
\cite[Theorem~2.13]{GuilhotJacon} give a description at integral
ratios. That description concerns a single choice of parameters.
Bonnaf\'e's semicontinuity problem \cite{BonnafeSemi} asks how the
cell partitions change when a wall is crossed.

In type $B_n$ write $a$ for the weight of an adjacent transposition
and $b$ for that of the first sign change. The asymptotic theory of
Bonnaf\'e and Iancu \cite{BI,BonnafeAsym,GIa} uses pairs of ordinary
tableaux. Geck's relative cells \cite{GeckInduction,GeckRelative}
give the associated parabolic coordinates. The domino description
of \cite{BGIL} and the work on changes of rank and word relations
\cite{BonnafeCells,PietrahoRelation,PietrahoModules,Taskin} extend
the tableau approach. Vogan classes and the last wall were studied
in \cite{BGVogan,Howse,HowsePietraho}. Restricting the graph to
bidirectional generator edges gives the finer partition into
molecules \cite[Theorem~1.1]{ZhangMolecules}. Here a single
comparison may use any number of generator edges on one side.

For equal parameters Lusztig and Xi \cite{LusztigXi} obtain a
particularly strong factorization. In the finite formulation of
\cite[Theorem~4.1(c)]{GeckOrder}, $x\leLR y$ implies
$x\leL z\sim_R y$ for some $z$, where $\sim_R$ means membership
in the same right cell. Geck \cite[Remark~4.2]{GeckOrder} asks
about unequal parameters. The positivity theorem of Elias and
Williamson \cite{EW} explains why the weaker condition
$x\leL z\leR y$ holds for positive equal weights. In general one
can use the character formula for a left--right cell intersection
\cite{BonnafeGeckInvolutions,GeckFS} to measure how many changes
of side are necessary. At a wall the relevant supports come from
constructible characters \cite{GeckConstructible,GeckConstructibleErratum}.

The representation-theoretic comparison uses rational Cherednik
category $\Oo$ and the Knizhnik--Zamolodchikov functor \cite{GGOR},
parabolic functors \cite{BE}, the weight restrictions in
\cite{DunklGriffeth} and highest-weight covers \cite{Rouquier,Losev}.
Tang \cite{TangP,TangDomino} established the finite-type cell
results and the local comparison for the original cell lattices.
We use that comparison to rearrange a filtration for any lower
set of the recursive order. The integral description of Rouquier
blocks \cite{ChlouverakiBook,ChlouverakiSurvey} permits specialization
of the resulting ideals to nonnegative weights. The arguments on
alternating paths, the asymptotic diameter and the quasisplit
example are independent of the local Cherednik comparison.

\begin{theorem}[Orders and alternating paths]\label{thm:main}
Let $(W,S)$ be a finite Coxeter system with a nonnegative weight
function $L$ into a totally ordered abelian group. Attach an irreducible
character to the two-sided cell whose ordinary representation
contains it, in Geck's convention. The support of a one-sided
cell is the set of irreducible constituents of its character,
using inversion for right cells.
For $x\leLR y$, let $d_{LR}(x,y)$ be the least number of alternating
left and right comparisons from $y$ down to $x$, allowing either
initial side. Write $D(W,L)$ for its maximum. In $B_n$, let $D_d$
be the maximum with exactly $d$ more negative letters in $x$ than
in $y$. Inside a two-sided cell $\mathcal C$, use just left and
right equivalences and denote the resulting diameter by
$\operatorname{diam}_{\sim}(\mathcal C)$.
\begin{enumerate}
\item On the ordinary irreducibles of $W$ one has
$\leLR\,\subseteq\,\preceq_L$, and hence equality. This proves
Geck's Conjecture~2.12.
\item For positive integral weights in type $B$, the recursive
order at $b/a=r\in\ZZ_{>0}$ is the reflexive transitive closure
of the orders in the adjacent open intervals $(r-1,r)$ and $(r,r+1)$.
\item For a prescribed sequence of $k\ge2$ alternating sides,
take the union of the cell supports weakly below $y$ on the first
side and the union of those weakly above $x$ on the last.
A path exists precisely when some label of the first union
reaches one of the second in $k-2$ steps. One step takes a
constituent of a left cell to a constituent of any weakly lower
left cell, allowing equality. For $k=2$ the unions must meet.
\item For positive integral weights, $n\ge2$ and $b>(n-1)a>0$,
\[
 D_d(B_n,L)=\min\{n,d+2\}\quad(0\le d\le n),\qquad
 D(B_n,L)=n.
\]
Consequently there is no rank-independent bound for alternating length over finite positively weighted Coxeter systems.
At an integral wall $b=ra$, $1\le r<n$, one has
\[
 \max_{\mathcal C\subseteq B_n}\operatorname{diam}_{\sim}(\mathcal C)=r+1,
 \qquad D(B_n,L)\ge r+1.
\]
At $b=(n-1)a$, the explicit sharpness interval specializes to a two-sided cell of diameter $n$.
\item For $n\ge3$ and positive integral weights $b>a$ in $B_n$,
there are $x\leLR y$ for which neither $x\leL z\leR y$ nor
$x\leR z\leL y$ holds for any $z$. The same failure occurs for
$(a,b)=(2,1)$ in $B_6$.
\end{enumerate}
\end{theorem}

Section~\ref{sec:prelim} records the notation and the external inputs. Sections~\ref{sec:order}--\ref{subsec:orderspecialization} establish the homological comparison and its specialization. Section~\ref{sec:paths} studies coordinate intersections and alternating paths, while Section~\ref{sec:recursive-paths} relates them to parabolic induction and wall specialization of the recursive preorder. Section~\ref{sec:asymptotic-diameter} determines the exact asymptotic diameters, and Section~\ref{sec:wall-diameter} studies the incidence of cells at integral walls. Section~\ref{sec:obstructions} gives explicit obstructions to one-sided factorization.

\section{Preliminary}\label{sec:prelim}

\subsection{Coxeter groups, Hecke algebras and cells}

Let $(W,S)$ be a finite Coxeter system, with Coxeter length $\ell$ and longest element $w_0$. In type $B_n$ write $W_n=W(B_n)$, realized by signed permutations $w=(w_1,\ldots,w_n)$ whose absolute values form a permutation of $1,\ldots,n$. Right multiplication by $t$ negates the first letter, while right multiplication by $s_i$ interchanges positions $i,i+1$. The group $W_0$ is trivial, and in $W_n$ the longest element is $(-1,-2,\ldots,-n)$. Let $\Gamma$ be a totally ordered abelian group. A weight function $L:W\to\Gamma$ is additive on length-additive products; in type $B_n$ put $a=L(s_i)$ and $b=L(t)$. All weights in this paper are nonnegative unless a more restrictive range is specified.
Here length is the minimum number of simple reflections in an
expression. The simple weights are constant on conjugacy classes
and determine $L$. For a finite group $U$ write $\Irr(U)$ for its
ordinary irreducible characters. For characters $\chi,\psi$ write
$\langle\chi,\psi\rangle_U$ for their usual inner product.
The support of $\chi$ consists of the irreducibles with nonzero
multiplicity. A lower set of a preorder contains every predecessor
of each of its members. Its complement is an upper set. A linear
extension of the order on equivalence classes lists predecessors
first. We use a \emph{flag} to mean a finite increasing filtration
of modules.

Let $\Aa=\ZZ[\Gamma]$ be the parameter group ring, with basis $\{v^g:g\in\Gamma\}$ with $v^g v^h=v^{g+h}$. The Hecke algebra has the multiplication rule
\[
 T_sT_w=\begin{cases}
 T_{sw},&\ell(sw)>\ell(w),\\
 T_{sw}+(v^{L(s)}-v^{-L(s)})T_w,&\ell(sw)<\ell(w).
 \end{cases}
\]
Write $\Hh$ for the Hecke algebra with standard $\Aa$-basis $(T_w)_{w\in W}$, and $\Hh_n=\Hh$ in type $B_n$. The $\Aa$-linear anti-involution $*$ is given by $T_w^*=T_{w^{-1}}$. In particular, $(T_s-v^{L(s)})(T_s+v^{-L(s)})=0$. The bar involution is semilinear with $\overline{v^g}=v^{-g}$ and $\overline{T_w}=T_{w^{-1}}^{-1}$. Define $\Aa_{<0}$ and $\Aa_{>0}$ as the additive subgroups spanned by monomials of strictly negative and strictly positive exponent, respectively. We use the two bar-invariant bases: $C_w^-$ is congruent to $T_w$ modulo $\sum_{y<w}\Aa_{>0}T_y$, and $C_w^+$ is characterized by
\[
 \overline{C_w^+}=C_w^+,\qquad
 C_w^+\in T_w+\sum_{y<w}\Aa_{<0}T_y.
\]
Here $<$ denotes the strict Bruhat order, defined by the reduced-subword criterion. Both bases exist by the Kazhdan--Lusztig construction \cite{LusztigBook}. The $\Aa$-linear algebra involution $\dagger$, specified by $T_s^\dagger=-T_s^{-1}$, commutes with $*$ and satisfies
\begin{equation}\label{eq:dagger}
 C_w^-=(-1)^{\ell(w)}(C_w^+)^\dagger.
\end{equation}
The two bases therefore give identical preorders. Unless specified otherwise, we abbreviate $C_w^+$ to $C_w$.

Write $h_{x,y,z}$ for the coefficient of $C_z$ in $C_xC_y$. The left preorder $\leL$ is generated by $z\leL y$ whenever $h_{s,y,z}\neq0$ for some simple reflection $s$. The right preorder $\leR$ is defined by right multiplication and the two-sided preorder $\leLR$ is generated by both. The equivalence relations obtained by requiring comparison in both directions are written $\sim_L$, $\sim_R$, and $\sim_{LR}$. Their classes are the left, right, and two-sided cells. For a left cell $\mathfrak l$, let $V_{\mathfrak l}$ be its cell module: the quotient of the span of the $C_w$ lying weakly below $\mathfrak l$ by the span of those lying strictly below it. Its distinguished coordinate basis is indexed by $w\in\mathfrak l$. Specializing all parameter monomials to $1$ gives an ordinary $W$-module; write $\chi_{\mathfrak l}$ for its character. We identify irreducible ordinary characters with their representation labels. The character depends on the basis convention; whenever both conventions are relevant we specify $C^+$ or $C^-$. The definition for a two-sided cell gives a bimodule quotient. We call a submodule \emph{coordinate} when it is spanned by a subset of the indicated basis. The same terminology is used for subquotients of coordinate modules, with their inherited bases.

Write $\mathcal R(w)=\{s\in S:\ell(ws)<\ell(w)\}$ and $\mathcal L(w)=\mathcal R(w^{-1})$ for the right and left descent sets. For positive weights the simple-generator KL multiplication rule gives $C_sC_w=(v^{L(s)}+v^{-L(s)})C_w$ if $sw<w$; if $sw>w$, every nonzero KL coordinate of $C_sC_w$ has left descent $s$. The analogous statements hold on the right by inversion \cite{LusztigBook}. For equal positive parameters the coefficients in products of $C^+$ basis elements are nonnegative Laurent polynomials by Elias--Williamson \cite{EW}. Left comparison implies reverse inclusion of right descent sets, and right comparison implies reverse inclusion of left descent sets, for positive weights. Inversion interchanges the two preorders. Length-additive multiplication gives $xy\leL y$ and $xy\leR x$. Right multiplication by $w_0$ reverses the right preorder, left multiplication reverses the left preorder, and the corresponding cell-character duality tensors the labels by the sign character \cite[Proposition~11.6 and Corollary~11.7]{LusztigBook}.

We will need the boundary case $a=0<b$ in type $B_n$.
Write $\mathcal N(w)=\{i:w_i<0\}$. Then
\[
   x\leL y\quad\Longleftrightarrow\quad
   \mathcal N(x)\supseteq\mathcal N(y).
\]
Indeed the zero-weight subgroup is $\mathfrak S_n$. In the
factorization of a signed permutation as a permutation times a
diagonal sign change, the second factor negates exactly the
positions in $\mathcal N(w)$. By
\cite[Proposition~2.10 and Corollary~2.12(a)]{BonnafeSemi},
the left comparison reduces to that on the commuting sign
changes. In each rank-one factor the nonidentity generator lies
strictly below the identity. Taking the product gives the formula.

\subsection{Robinson--Schensted and domino insertion}

A partition is a weakly decreasing finite sequence of positive
integers, with missing parts interpreted as zero. Its size is the sum
of its parts. A bipartition of $n$ is an ordered pair of partitions
whose sizes sum to $n$. For partitions of equal size, $\lambda\unlhd\mu$ denotes dominance, that is, $\sum_{j\le i}\lambda_j\le\sum_{j\le i}\mu_j$ for every $i$. A standard Young tableau is a filling of a partition diagram by distinct ordered labels that increase along rows and columns. A standard bitableau is a pair of such tableaux with labels
$1,\ldots,n$ used once in total. For a word of distinct letters, ordinary Robinson--Schensted row insertion produces an insertion tableau and a recording tableau of the same shape. For permutations it is a bijection onto pairs of standard Young tableaux of the same shape, with inversion interchanging the two tableaux. Restricting the word to an interval of its alphabet gives the corresponding restriction and rectification of the insertion tableau. In particular deletion of its smallest letter amounts to deleting the smallest entry of the insertion tableau and sliding the empty square by jeu de taquin to a removable corner. At each step the smaller of the entries immediately to the right and below slides into the vacancy, using the only available entry when necessary. Reverse jeu de taquin reverses these slides. We use these standard insertion properties in Section~\ref{sec:asymptotic-diameter}; see \cite{vanLeeuwen,Sagan}. For equal positive weights in type $A$, a left cell fixes the recording tableau and a right cell fixes the insertion tableau \cite{KL,Sagan}. In type $A$, the two-sided KL preorder on ordinary representation labels is partition dominance \cite{GeckOrder}.

For a partition $\lambda=(\lambda_1,\lambda_2,\ldots)$ we identify its diagram with the squares $(i,j)$, $1\leq j\leq\lambda_i$. Row and column indices start at one. A domino consists of two squares with a common edge. A removable domino, also called a domino corner, is one whose removal leaves a partition diagram. Repeated removal of domino corners leaves the unique $2$-core, which is the staircase $\delta_r=(r,r-1,\ldots,1)$. Write $\Lambda_r(n)$ for the set of partitions of size $|\delta_r|+2n$ with this core. A standard rank-$r$ domino tableau is a chain of partitions from $\delta_r$ to $\lambda$ obtained by adding one domino at a time; its added dominoes are labelled $1,\ldots,n$ in order and the core is filled with zeroes. Equivalently, the positive labels form pairs of adjacent squares and the entries weakly increase along rows and columns. We use $d(T)$ for the removable domino labelled $n$ in $T$ and $T^-$ for the tableau obtained by removing it. Transposition of partitions and tableaux is denoted by $\top$. Write $M_r(\lambda)$ for the set of standard rank-$r$ domino tableaux of shape $\lambda$.

The rank-$r$ domino correspondence is the bijection
\begin{equation}\label{eq:RS}
 G_r:W_n\longrightarrow\coprod_{\lambda\in\Lambda_r(n)}
     M_r(\lambda)\times M_r(\lambda),\qquad
 w\longmapsto(P^r(w),Q^r(w)).
\end{equation}
We use the conventions of \cite{vanLeeuwen,Taskin,Lam}. Positive letters insert horizontally into the first row; negative letters insert vertically into the first column; each insertion restores displaced dominoes by the domino bumping rules. The recording tableau records the two new squares at each insertion. Inverse insertion removes the indicated last corner from the insertion shape and returns the previous insertion tableau and the last signed letter. The following standard properties will be used:
\begin{align}
 G_r(w^{-1})&=(Q^r(w),P^r(w)),\label{eq:inverse}\\
 G_r(w_0w)&=((P^r(w))^\top,(Q^r(w))^\top),\label{eq:transpose}
\end{align}
where $w_0=(-1,-2,\ldots,-n)$ is the longest element of $W_n$. The restriction of $Q^r(w)$ to its labels $1,\ldots,n-1$ is the recording tableau of the prefix $(w_1,\ldots,w_{n-1})$ after standardizing the absolute values (retaining signs). The corresponding insertion tableau standardizes in the same way. These facts follow from the insertion and inverse insertion rules; see also \cite[\S2]{PietrahoRelation} and \cite[\S4.1]{TangP}.

\begin{example}\label{ex:rankone}
For $n=1$ the identity inserts a horizontal domino at the end of the first row of $\delta_r$, and $t$ inserts a vertical domino at the end of the first column. For $r=1$ their common insertion and recording tableaux are, respectively,
\[
 \begin{array}{|c|c|c|}\hline 0&1&1\\\hline\end{array}
 \quad\hbox{and}\quad
 \begin{array}{|c|}\hline 0\\\hline1\\\hline1\\\hline\end{array}.
\]
Thus negating the letter transposes the shape and interchanges the two orientations, as in \eqref{eq:transpose}.
\end{example}

\subsection{Two-quotients and generic representation labels}

For $k$ at least the number of rows of $\lambda$, the beta numbers of $\lambda$ at length $k$ are $p_i=\lambda_i+k-i$, $1\leq i\leq k$. They are distinct nonnegative integers. Separating them according to parity, subtracting the parity and dividing by two, and then subtracting the runner staircases from the decreasing lists gives the two-quotient. We fix the convention
\begin{equation}\label{eq:quotient}
 q_r(\lambda)=(\alpha,\beta),\qquad k\equiv r+1\pmod2,\qquad\text{even runner first}.
\end{equation}
Increasing $k$ by two leaves the pair unchanged. The empty quotient corresponds to $\delta_r$, while $|\alpha|+|\beta|=n$. Increasing $k$ by one interchanges the two runners. Transposition gives $q_r(\lambda^\top)=(\beta^\top,\alpha^\top)$. Removing a domino from a partition corresponds to removing a box from one component of its quotient. This is the usual two-runner abacus correspondence, with the convention in \cite[\S4.1]{TangP}. It also identifies the number of standard domino tableaux with the number of standard bitableaux of the quotient.

\subsection{Generic cell labels and Schur elements}\label{subsec:leading}

We use the Wedderburn decomposition of a split semisimple algebra as a direct sum of full matrix algebras $\operatorname{End}_K(V_E)$, where $V_E$ ranges over its simple left modules. For the generic finite Hecke algebra, Tits deformation identifies simple characters with ordinary Coxeter group characters at the augmentation of the parameters. For a module free over the parameter ring, specialization at the augmentation preserves the multiplicities with respect to these labels; see \cite{GeckPfeiffer,GeckJacon}.

For integral weights put $\Aa=\ZZ[v,v^{-1}]$ and let $\tau$ denote the standard trace $\tau(T_w)=\delta_{w,1}$. The generic Hecke algebra is split semisimple over a suitable splitting field, and its simple labels correspond by Tits deformation to ordinary irreducibles of $W$. The generic Schur elements $s_E(v)$ are determined by $\tau=\sum_E s_E(v)^{-1}\tr_E$. Write $A(E)=\tfrac12\deg s_E(v)$. The sign character is $\sgn(w)=(-1)^{\ell(w)}$; write $E^\varepsilon=E\otimes\sgn$. The irreducible representations of the finite Coxeter groups under consideration are self-dual. An ordinary irreducible of $W_n$ is labelled by a bipartition; the second component belongs to the negative coordinate-sign character, and twisting by the Coxeter sign character interchanges and transposes both components.

\begin{theorem}[Tang \cite{TangP,TangDomino}]\label{thm:inputs}
For positive integral weights on $B_n$, Lusztig's properties P1--P15 hold \cite[Theorems~1 and~4.1]{TangP}. If $ra<b<(r+1)a$, the labelled classification of \cite[Theorem~4.1, Lemma~4.4 and \S4.4]{TangP} and the cell relations in \cite[Theorem~1.1]{TangDomino} give the following description. The left cells are the recording fibres, right cells the insertion fibres, and two-sided cells the shape fibres; the left cell modules are generically irreducible. The $C^+$-label for the shape with $q_r(\lambda)=(\alpha,\beta)$ is
\begin{equation}\label{eq:label}
 E_\lambda=(\beta^\top,\alpha^\top).
\end{equation}
\end{theorem}
The opposite convention $C^-$ has label $(\alpha,\beta)$ by \eqref{eq:dagger}. We use the labelled classification and the fifteen properties, rather than unsigned cellularity. The asymptotic classification itself is known independently from \cite{BI,BonnafeAsym}.

We also recall the classical formula for two left cells $\Gamma,\Delta$:
\[
 |\Gamma\cap\Delta^{-1}|=\langle\chi_\Gamma,\chi_\Delta\rangle_W,
\]
where the pairing is the ordinary character inner product, and both
cell characters use the same convention. For positive weights see
\cite[Proposition~1.7]{BonnafeGeckInvolutions}. For nonnegative
integral weights see \cite[\S3, Corollary~3.9]{GeckFS}.
For an ideal spanned by cell coordinates, the successive cell
quotients add in the ordinary character ring. The same holds for
the quotient by a coordinate ideal.

\subsection{Rational Cherednik algebras and category \texorpdfstring{$\Oo$}{O}}\label{subsec:O}

We recall the local comparison results of \cite[\S4.2, Lemmas~4.6--4.8]{TangP}. They will only be used for positive integral weights in an open parameter interval. Let $\zeta$ be any root of unity, choose a positive real logarithmic lift $\xi$ with $\exp(2\pi\mathrm i\xi)=\zeta$, and put
\[
 R=\CC[[u]],\qquad v=\exp(2\pi\mathrm i(\xi+u)),\qquad K=\CC((u)).
\]
For a real reflection group acting on its complexified reflection representation $\mathfrak h$, put $\mathfrak h_R=R\otimes_\CC\mathfrak h$ and $\mathfrak h_R^*=R\otimes_\CC\mathfrak h^*$. The rational Cherednik algebra $H_c$ over $R$ is generated by $W$, $\mathfrak h_R$ and $\mathfrak h_R^*$, with the natural conjugation action of $W$, commuting generators within each polynomial part, and the mixed relation
\[
 [y,x]=x(y)-\sum_{s}c_s\,\alpha_s(y)x(\alpha_s^\vee)s
\]
where the sum is over reflections in $W$, $\alpha_s\in\mathfrak h^*$ and $\alpha_s^\vee\in\mathfrak h$ are a root and coroot with $\alpha_s(\alpha_s^\vee)=2$, and the parameter $c_s$ is constant on conjugacy classes. The PBW theorem identifies its underlying $R$-module with $\operatorname{Sym}_R(\mathfrak h_R^*)\otimes RW\otimes\operatorname{Sym}_R(\mathfrak h_R)$. The category $\Oo_R$ consists of the finitely generated modules with locally nilpotent action of the annihilating polynomial generators, and its standard module with ordinary label $U$ is $H_c\otimes_{\operatorname{Sym}_R(\mathfrak h_R)\rtimes RW}(R\otimes_\CC U)$, with the annihilating generators acting by zero on $R\otimes U$ \cite{GGOR}. We use the anti-involution fixing $x$, sending $y$ to $-y$ and $w$ to $w^{-1}$, checked explicitly in Section~\ref{sec:order}.

The substitution above identifies $R$ with the completion of $\CC[v,v^{-1}]$ at $v=\zeta$ because the linear coefficient of $v-\zeta$ in $u$ is nonzero. Write $\Hh_R=R\otimes_{\Aa}\Hh_n$. The deformed rational Cherednik category $\Oo_R$ along this parameter line is a split highest-weight category with standard objects $\Delta_R(U)$ indexed by ordinary $W_n$-irreducibles $U$. We use the usual realization of this category by a finite free split quasi-hereditary $R$-algebra. Its standard modules are free over $R$, and the special fibre has simple objects $L(U)$, the simple heads of $\Delta(U)=\CC\otimes_R\Delta_R(U)$. In this paragraph $L(U)$ denotes a simple object, not the weight function. The duality fixing the simple labels gives BGG reciprocity: the kernel of the projective cover's standard quotient $P(U)\twoheadrightarrow\Delta(U)$ is standard-filtered, with multiplicity of $\Delta(U')$, $U'\ne U$, equal to $[\Delta(U'):L(U)]$. See \cite{GGOR,Rouquier}.
A standard filtration has successive quotients among the standards.
An exact sequence of standard-filtered objects is a short exact
sequence in the ambient category with all three terms so filtered.
In particular $\Ext^1$ between two standards may be computed by
classes of extensions in this exact category. We use the homological
duality of \cite[Lemma~4.1, (5), Remark~4.5 and \S4.3.2]{GGOR}.
After the anti-involution, duality on a standard is given by the
dual ordinary label tensored with the determinant, with cohomological
degree $\dim\mathfrak h$ before shifting. For the real reflection
groups here the determinant is the sign. See \cite[\S2.5]{Losev}
and \cite[proof of Lemma~4.7]{TangP} for deformations. We give the integral argument in Section~\ref{sec:order}.

The exact Knizhnik--Zamolodchikov functor $\KZ_R$ is represented by a projective object $P_{\KZ}$. It sends $P_{\KZ}$ to the regular Hecke module in the monodromy normalization fixed in \cite[\S4.2, p.~23]{TangP}; put $F_R(M)=(\KZ_R(M))^\dagger$ using the twist of \eqref{eq:dagger}. In type $B$ the Dunkl--Griffeth parameters are $c_0=-2a(\xi+u)$, $d_0-d_1=-4b(\xi+u)$, $d_0+d_1=0$. For a box $(i,j)$ in colour $k\in\{0,1\}$ of a bipartition define the charged content
\begin{equation}\label{eq:content}
 c(i,j,k)=\begin{cases}j-i+b/a,&k=0,\\ j-i,&k=1.\end{cases}
\end{equation}
We use the following necessary composition-factor condition, as extracted in \cite[Lemma~4.6]{TangP} from the triangular generalized weight formula of Dunkl--Griffeth \cite[Theorem~1.3(a), equations (4.3)--(4.4)]{DunklGriffeth}, in the above parameter normalization, if $[\Delta(U):L(U')]\ne0$, there exists a bijective matching between the boxes of $U$ and those of $U'$ whose charged contents weakly increase. In fact the necessary degree condition is $m=4a\xi(c'-c)\in\ZZ_{\geq0}$ with the specified parity of the colours. This is the input in \cite[Lemma~4.6]{TangP}. The generic fibre of $\Oo_R$ is split semisimple.

We take the following two local statements from Tang's finite-type argument at every completion $R$ above in the specified chamber. Statement (K1) is the conclusion of \cite[Lemma~4.7]{TangP}, with its proper-rank hypotheses supplied by the finite-type induction in \cite[Theorem~4.1]{TangP}. Statement (K2) uses the enlarged-cover comparison in \cite[proof of Lemma~4.8, pp.~27--29]{TangP}. The lemma itself concerns spectral threshold ideals.
\begin{enumerate}
\item[(K1)] For an original $C^+$ left cell module with generic character $E$, there is an $R$-linear Hecke-module isomorphism with $F_R\Delta_R(E\otimes\sgn)$.
\item[(K2)] The enlarged cover is represented by a projective object $Q_R=P_{\KZ}\oplus\bigoplus_s\operatorname{Ind}_s\Delta_s^+$, where $\operatorname{Ind}_s$ is parabolic induction from $\langle s\rangle$, $\Hh_{s,R}$ is its rank-one Hecke algebra over $R$, and the rank-one projective standards $\Delta_s^+$ map to the one-dimensional $\Hh_{s,R}$-modules $S_s^+$ of $T_s$-eigenvalue $v^{L(s)}$. Put
\[
 T_R=\Hh_R\oplus\bigoplus_s\Hh_R\otimes_{\Hh_{s,R}} S_s^+,\qquad
 B_R=\operatorname{End}_{\Oo_R}(Q_R)^{\rm op}.
\]
The comparison identifies $B_R$ with $\operatorname{End}_{\Hh_R}(T_R)^{\rm op}$. Write $\widetilde F_R=\Hom_{\Oo_R}(Q_R,-)$ and $G_T=\Hom_{\Hh_R}(T_R,-)$. On standard-filtered objects Tang's comparison gives the natural isomorphism $\widetilde F_R(M)\simeq G_T(F_R(M))$ of left $B_R$-modules. Moreover, $\widetilde F_R$ induces an exact equivalence of the standard-filtered subcategory of $\Oo_R$ onto the full subcategory of $B_R$-modules admitting finite filtrations by the images $\widetilde F_R(\Delta_R(U))$. This latter subcategory is extension-closed in $B_R$-modules; no such assertion about all Hecke modules is needed. The idempotent for the $\Hh_R$ summand recovers the original Hecke module and action. The integral comparison and exact equivalence here concern the enlarged cover, not the ordinary KZ functor alone.
\end{enumerate}
The parabolic compatibility in (K2) is as in \cite{Losev}; the relevant cover criteria are \cite[Lemma~4.3]{Losev} and \cite[Propositions~4.41--4.42]{Rouquier}. We use (K1)--(K2) in their exact-category form; in particular we do not need a lifting assertion for arbitrary extensions of Hecke modules.

Finally, the Schur elements in type $B$ have zeros at nonzero complex numbers only at roots of unity for positive integral parameters; away from these points the generic block idempotents are regular, by the Schur product formula \cite{GeckJacon,TangP}. For all positive real $v$, including at nonnegative integral weights, the standard trace defines a positive definite Hermitian form
\begin{equation}\label{eq:traceform}
 \langle h,k\rangle_v=\tau(hk^*),
\end{equation}
where $*$ is extended conjugate-linearly. The trace-dual basis of $(T_w)_w$ is $(T_{w^{-1}})_w$, so the standard basis is orthonormal for this form, for every $v>0$. The adjoint of left multiplication by $h$ is left multiplication by $h^*$, by the trace property. In particular every two-sided ideal in a specialized algebra has a two-sided orthogonal complement: both left and right actions are closed under taking adjoints. In a semisimple fibre the projection onto a sum of simple blocks is therefore left multiplication by its central identity idempotent, which is self-adjoint. The Gram matrix in the basis $C_w^+$ tends to the identity as $v\to+\infty$, while in the basis $C_w^-$ it does so as $v\to0^+$, by the respective triangular defining expansions. On a subquotient by coordinate left ideals use the quotient form, obtained by identifying it with the orthogonal complement of the denominator in the numerator; its Gram matrix has the same identity limit by the Schur complement formula.
For two consecutive factors of a coordinate flag the following
two steps from the proof of \cite[Lemma~4.8, pp.~27--29]{TangP}
will be useful. First, applying $G_T$ is exact on the coordinate
sequence. Each rank-one summand tests the $v^{L(s)}$-eigenspace
of $T_s$, spanned by the coordinates with left descent $s$.
The other coordinates cannot occur in an eigenvector since
$v^{L(s)}+v^{-L(s)}$ is nonzero in the deformation ring. Hence
(K1)--(K2) lift the sequence together with its maps. Second, for
two distinct generic simple labels the unique generic projection
onto the first factor, if regular at all nonzero parameters, has
a bar-invariant Laurent matrix. The trace form gives a bound at
infinity and identifies its limit with the coordinate projection.
The proof of this second step uses local splitting, regardless of
the order that supplies it.

\subsection{The recursive induction order}\label{subsec:orderprelim}

For a finite Coxeter system $(W,S)$ and a nonnegative weight $L$ in a totally ordered abelian group, let $E_v$ be the generic Hecke irreducible with ordinary label $E$. Define $\mathbf a_L(E)$ as the least nonnegative exponent $g$ such that $v^g\operatorname{tr}_{E_v}(T_w)$ has no negative exponents for all $w\in W$; these traces belong to the group algebra over a splitting coefficient field \cite[Definition~2.4]{GeckOrder}. For integral weights the equivalent Schur-element formula and sign notation are
\[
 \mathbf a_L(E)=-\tfrac12\operatorname{mindeg}_v s_E(v),\qquad E^\varepsilon=E\otimes\sgn.
\]
The representation value is distinct from the element function $\aKL(z)$, defined for integral weights by $\max_{x,y\in W}\deg_v h_{x,y,z}$, with zero coefficients omitted. The equality $A(E)=\mathbf a_L(E^\varepsilon)$ follows from the sign involution on the generic representations and Schur elements. For $I\subseteq S$ let $W_I=\langle I\rangle$ be the standard parabolic subgroup, with restricted weight function $L|_{W_I}$ and longest element $w_I$. Let $M\rightsquigarrow_L E$ mean that $E$ occurs in $\operatorname{Ind}_{W_I}^W M$ and $\mathbf a_{L|_I}(M)=\mathbf a_L(E)$. This is ordinary induction with the truncation specified by the $a$-value. For the trivial group the relation $\preceq_L$ is equality. Inductively it is the reflexive transitive closure of the following relations: for $I\subsetneq S$, $M\preceq_{L|_I}N$, $U$ a constituent of $\operatorname{Ind}_{W_I}^W M$, and $N\rightsquigarrow_L V$, put $U\preceq_L V$ and $V^\varepsilon\preceq_L U^\varepsilon$. Equivalently the order is stable under reversing the pair and twisting both labels by sign. The order on the representation labels induced by the two-sided KL cell order is written $\leLR$, with the convention of \cite{GeckOrder} (the $C^-$ convention here). Each irreducible belongs to the two-sided cell whose cell representation contains it: a linear extension of the two-sided cell order filters the generic split semisimple algebra by coordinate two-sided ideals, and the full matrix block of an irreducible occurs in exactly one layer. The corresponding characterization by coordinate two-sided ideals will also be used. Lusztig's families are defined by induction on rank: the trivial group has one family, and in higher rank the family equivalence is generated by pairs $E,E'$ for which some proper standard parabolic has two labels $M,N$ in the same family, with $M\rightsquigarrow_L E$ and $N\rightsquigarrow_L E'$, or with $M\rightsquigarrow_L E^\varepsilon$ and $N\rightsquigarrow_L (E')^\varepsilon$. In particular two labels in one family are mutually comparable for $\preceq_L$. For nonnegative weights Geck \cite[Definition~2.10, Proposition~3.4 and Conjecture~2.12]{GeckOrder} establishes $\preceq_L\,\subseteq\,\leLR$ and asks for equality. The convention in Section~2 of \cite{GeckOrder} is $L(s)\ge0$; thus zero generator weights are included in the conjecture. We use the known equal-parameter case and the remaining finite irreducible types $F_4$ and $I_2(2m)$ with unequal positive weights, as in \cite{GeckOrder}. The order is compatible with products of Coxeter groups \cite[Remark~2.8]{GISymbol}. In an open type $B$ chamber, the label of a shape in the $C^-$ convention is $q_r(\lambda)$ by \eqref{eq:label} and the sign twist.

For use with Section~\ref{subsec:O}, we recall the spectral vanishing following \cite[Lemma~4.6]{TangP} and the proper-source theorem \cite[Lemma~4.11]{TangP}. For type $B$ in an open chamber or type $A$ with positive weights, Tang's residue composition-factor bound (the valuation $a_{\mathrm{Sch}}$ of \cite[Lemma~4.6, p.~23]{TangP} is precisely our $\mathbf a_L$, not $A$) says that $[\Delta(V):L(U)]\ne0$ with $U\ne V$ implies $\mathbf a_L(U)<\mathbf a_L(V)$. The same bound holds for products, and yields the following vanishing over $R$ as stated in \cite[pp.~24--25]{TangP}. In our notation this gives
\begin{equation}\label{eq:spectral-ext}
 \Ext^1_{\Oo_R}(\Delta_R(V),\Delta_R(U))=0
 \quad\text{if }\mathbf a_L(V)\geq\mathbf a_L(U).
\end{equation}
The proper truncated-source assertion needed below is as follows: if the Coxeter group has positive rank and $\mathbf a_L(V)\leq\mathbf a_L(V^\varepsilon)$, there are $I\subsetneq S$ and $M\in\Irr(W_I)$ such that $M\rightsquigarrow_L V$, $V$ has multiplicity one in $\operatorname{Ind}_{W_I}^W M$, and every other constituent $G$ satisfies $\mathbf a_L(G)>\mathbf a_L(V)$. In type $B$ this follows from \cite[Lemma~4.11, p.~31]{TangP} applied to $E=V^\varepsilon$: its hypothesis $A(E)\le A(E^\varepsilon)$ is exactly $\mathbf a_L(V)\le\mathbf a_L(V^\varepsilon)$. Twisting its proper source by the parabolic sign character converts its degree equality and strict inequalities into the stated $a$-value conditions, since induction commutes with the full sign twist; the type $A$ assertion follows from the ordinary Pieri rule and the partition $a$-value \cite[Chapter~I, \S5]{Macdonald}. For products, choose a nontrivial factor satisfying the inequality and use its source, retaining the full remaining factors. Additivity of the $a$-value gives the assertion. The inequality selects which of the two sign-related labels admits the stated source. The parabolic induction and restriction functors of Bezrukavnikov--Etingof \cite{BE} are exact and adjoint. We use their deformed versions and preservation of standard filtrations with ordinary branching multiplicities, as recalled in \cite[\S4.2]{TangP} (see also \cite{Losev}); their generic categories are semisimple. We use the KZ identification and lifting input of Section~\ref{subsec:O} in addition to these assertions.

\begin{table}[htbp]
\centering
\caption{Conventions used in the finite type $B$ argument.}\label{tab:conventions}
\begin{tabular}{@{}p{0.40\linewidth}p{0.47\linewidth}@{}}
\toprule
Object & Convention \\
\midrule
$C_w^+$, $C_w^-$ & Negative, respectively positive, nonleading exponents \\
$q_r(\lambda)=(\alpha,\beta)$ & Even runner first, beta-set length $k\equiv r+1\pmod 2$ \\
$C^+$ label & $(\beta^\top,\alpha^\top)$ \\
$C^-$ label & $(\alpha,\beta)$ \\
Cherednik standard for a $C^+$ cell & $\Delta_R(\alpha,\beta)$ under $F_R=\KZ_R^\dagger$ \\
$\mathbf a_L(E)$, $A(E)$ & $-\tfrac12\operatorname{mindeg}s_E$, respectively $\tfrac12\deg s_E$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Deformation and Rouquier blocks}

For the wall argument we also use the factorization of the Schur elements of finite Hecke algebras into a nonzero scalar, a monomial, and cyclotomic polynomials in parameter monomials \cite{ChlouverakiBook,GeckPfeiffer}. It gives the continuity of the $a$-values under rescaled parameter specialization when the limiting generic Hecke algebra is semisimple. The Rouquier ring over a suitable number field $F$ with ring of integers $\mathcal O_F$ is
\[
 \mathcal R_F=\mathcal O_F[v,v^{-1},(v^m-1)^{-1}:m\geq1].
\]
By \cite[Theorem~2.16, p.~106]{ChlouverakiSurvey}, Lusztig families coincide with Rouquier blocks for finite Coxeter Hecke algebras. The weight convention in Section~2A of that reference is explicitly $L:W\to\ZZ_{\ge0}$; thus the assertion includes zero generator weights, not just positive weights. In the notation above, its parameter $q$ is our $v$. A recursive lower set is a union of Lusztig families, hence the following block-integrality formula holds at a wall weight $L_0$:
\begin{equation}\label{eq:blockhyp}
 \sum_{E\in D}e_E\ \in\Hh_{\mathcal R_F}\qquad
 \text{for every lower set $D$ of $\preceq_{L_0}$.}
\end{equation}
Here $e_E$ is the generic primitive central idempotent with ordinary label $E$, and $\Hh_{\mathcal R_F}$ is the scalar extension of the Hecke algebra over the indicated ring (using a splitting number field). Indeed, the sum of the primitive central idempotents of a Rouquier block belongs to the Hecke algebra over $\mathcal R_F$ by the definition of these blocks. Equation~\eqref{eq:blockhyp} is the integrality input in our specialization argument.

\subsection{Alternating comparisons}\label{subsec:alternating-def}
For $\epsilon=L,R$, a one-sided comparison is a relation $x\leq_\epsilon y$.
The alternating length $d_{LR}(x,y)$ is the minimum length of a chain of such comparisons from $y$ down to $x$, in which the sides alternate; the length of the trivial chain is zero.
Consecutive comparisons on the same side can always be combined by transitivity.
Put $D(W,L)=\max_{x\leq_{LR}y}d_{LR}(x,y)$.
In type $B_n$, let $q(w)$ be the number of negative entries of the signed permutation $w$ and put
\[
D_d(B_n,L)=\max\{d_{LR}(x,y):x\leq_{LR}y,\ q(x)-q(y)=d\},
\]
when the set is nonempty.
The equivalence distance $d_{\sim}(x,y)$ inside a two-sided cell is defined in the same way with $\sim_L,\sim_R$ in place of the preorders.
Its maximum over the cell $\mathcal C$ is the equivalence diameter $\operatorname{diam}_{\sim}(\mathcal C)$ (with infinite distance if no such path exists).
For finite Coxeter systems with positive integral weights the following one-sided rigidity holds:
\begin{equation}\label{eq:rigid-cell}
 x\leq_\epsilon y,\quad x\sim_{LR}y\ \Longrightarrow\ x\sim_\epsilon y
 \qquad(\epsilon=L,R).
\end{equation}
For clarity, the properties used here are P4: $x\leLR y$ implies $\aKL(x)\ge\aKL(y)$; P9: $x\leL y$ and $\aKL(x)=\aKL(y)$ imply $x\sim_L y$; and P10: the right-hand analogue of P9. They are available in the positive equal-parameter, dihedral and $F_4$ cases \cite{LusztigBook,GeckOrder} and in type $B$ by Theorem~\ref{thm:inputs}. P4 makes the element $a$-function constant on two-sided cells, and P9--P10 give \eqref{eq:rigid-cell}; the latter is preserved by products. Consequently equivalence distance coincides with alternating length on pairs from the same two-sided cell.
For a parabolic subgroup $W_I$, write $X_I$ for the minimal representatives of the cosets $wW_I$. Every element is uniquely $w=du$, $d\in X_I$, $u\in W_I$, with $\ell(w)=\ell(d)+\ell(u)$; call $u$ the right parabolic component of $w$. The left parabolic component is obtained by inversion.
For a left cell $\Gamma$ of $W_I$, the set $X_I\Gamma$
is a union of left cells with character induced from $\Gamma$
\cite{GeckInduction}, \cite[Theorem~3.6]{GeckRelative}.
The right parabolic component preserves the left preorder by
the triangular expansions and their inverses in
\cite[Corollary~3.5]{GeckRelative}. Indeed the span of
$T_x C_u$ for $x\in X_I$ and $u$ in a parabolic left lower set is
an induced left ideal. The triangular expansions identify its KL
indices with the products $xu$ for the same set of $u$.

\subsection{Parabolic subgroups and relative cells}\label{subsec:parabolic-extra}

For standard parabolics $W_I,W_J$, each double coset $W_JdW_I$ has a unique minimum-length element $d$. Its intersection $d^{-1}W_Jd\cap W_I$ is a standard parabolic of $W_I$, say $W_K$. The elements of this double coset that are minimal in cosets of the form $W_J z$ are exactly $dv$ with $v\in W_I$ minimal in $W_Kv$. These facts follow from the standard Coxeter double-coset decomposition \cite{Humphreys}. Mackey decomposition expresses the restriction of an induced character as a sum over such double cosets of inductions of conjugate restricted characters; we use it with Frobenius reciprocity $\langle\operatorname{Ind} M,E\rangle=\langle M,\operatorname{Res} E\rangle$ in Section~\ref{sec:obstructions} \cite{Mackey,Serre}. For generators $g,h$ with $m(g,h)=3$, the right star operation on elements having exactly one of $g,h$ as right descents takes $w$ to the unique element of $\{wg,wh\}$ with the other descent; we use the relative-cell construction of
\cite[Theorem~3.6 and Proposition~3.9, arXiv v2]{GeckRelative}.
A bijection of parabolic left cells preserving the based action
coefficients induces such a bijection on their left translates,
keeping the minimal coset representative fixed. Compare
\cite[\S6]{BGVogan} for the star operations. In the unequal rank-two system on $t,s$ with $b>a>0$, the comparisons needed below are $\{w:s\leL w\}=\{1,s\}$ and $\{w:w\leR tst\}=\{tst,tsts\}$ \cite[\S8.8]{LusztigBook}.

\subsection{Symbols and further cell-theoretic inputs}\label{subsec:combinatorial-inputs}
We use the two-sided-cell identification for truncated induction in \cite[Lemma~3.3]{GeckOrder}: if $M\rightsquigarrow_L E$, the parabolic two-sided cell attached to $M$ is contained in the two-sided cell attached to $E$.

For type $A$ the ordinary irreducibles of $\mathfrak S_m$ are indexed by partitions $\lambda$ of $m$, and $\mathbf a_L(\lambda)=a\sum_i(i-1)\lambda_i$. Induction with the sign character of a symmetric-group factor of size $l$ adds a vertical strip of size $l$, with multiplicity one by the Pieri rule \cite[Chapter~I, \S5]{Macdonald}. For direct products the irreducible characters are external tensor products, Schur elements multiply, representation $a$-values add, and the element and recursive preorders are componentwise \cite{GeckPfeiffer,GISymbol}.

For type $B_n$ write $b=ra+b'$ with $0\le b'<a$. The symbol of a bipartition $(\alpha,\beta)$ has rows
\[
 \bigl(a(\alpha_i+N+r-i)+b'\bigr)_{1\le i\le N+r},
 \qquad
 \bigl(a(\beta_i+N-i)\bigr)_{1\le i\le N}
\]
for sufficiently large $N$, with missing parts zero. Let $Z$ be its combined multiset and $Z_0$ the multiset of the empty bipartition. The symbol formula is
\begin{equation}\label{eq:symbol-a}
 \mathbf a_L(\alpha,\beta)=\sum_{\{z,z'\}\subset Z}\min(z,z')
                 -\sum_{\{z,z'\}\subset Z_0}\min(z,z'),
\end{equation}
where pairs are pairs of distinct occurrences. Equivalently, for decreasingly ordered entries $z_1,\ldots,z_m$ the first sum is $\sum_i(i-1)z_i$. Families are the equality classes of the combined multiset for a common $N$. Geck--Iancu's generating rule \cite[Lemma~7.5]{GISymbol} allows the recursive order to be defined using only the parabolics $B_k\times\mathfrak S_l$, $k+l=n$, $l>0$, with sign on $\mathfrak S_l$, and their sign-reversed relations. The Pieri rule adds a vertical strip of $l$ boxes to the two diagrams in total: each row receives at most one box. Truncation means equality of the representation $a$-values including the summand $a\binom l2$ on the symmetric-group factor. We also use the monotonicity of $\mathbf a_L$ along $\preceq_L$, strict between different families \cite[Theorem~9.1 and Corollary~9.2]{GISymbol}.
For positive integral parameters the truncated part of this Pieri
induction is obtained by increasing the $l$ largest symbol entries
by $a$. If the cutoff splits a pair of equal entries, both choices
occur, each with multiplicity one
\cite[\S22.15 and Lemma~22.17, revised edition]{LusztigBook}.
For the ordinary constituents see \cite[Lemma~7.6]{GISymbol}.

We distinguish three results about comparisons. For equal positive
parameters Lusztig and Xi give $x\leLR y\Rightarrow x\leL u\sim_R y$
for some $u$ \cite{LusztigXi}, \cite[Theorem~4.1(c)]{GeckOrder}.
For an integral ratio in type $B$ the symbol criterion at fixed
parameters is \cite[Theorem~2.13]{GuilhotJacon}. In Bonnaf\'e's
semicontinuity formulation \cite{BonnafeSemi} a positive wall
relation is generated by the relations in the adjacent chambers.
This last assertion for cells follows from
\cite[Theorem~1.1(2)]{TangDomino}. For the last wall, where
$b=(n-1)a$, see also the intermediate-parameter description of
\cite{HowsePietraho}.

In the asymptotic range $b>(n-1)a>0$, signed Robinson--Schensted insertion consists of ordinary Robinson--Schensted insertion on the positive subword and on the absolute values of the negative subword. Denote the resulting insertion and recording bitableaux by $(P^+,P^-)$ and $(Q^+,Q^-)$; the recording labels are the positions in the full word. Left cells have common recording bitableau, right cells common insertion bitableau, and two-sided cells common shape. In our $C^-$ convention the irreducible label is
\[
 (\operatorname{sh} P^+,(\operatorname{sh} P^-)^\top).
\]
These statements use the asymptotic results of \cite{BI,BonnafeAsym,GIa,GeckRelative}. The two-sided order on these labels equals bipartition dominance \cite[Example~8.1]{GISymbol}:
\begin{equation}\label{eq:asymdom}
 (\lambda,\mu)\unlhd(\alpha,\beta)
 \ \Longleftrightarrow\
 \sum_{i\le j}\lambda_i\le\sum_{i\le j}\alpha_i,\quad
 |\lambda|+\sum_{i\le j}\mu_i\le|\alpha|+\sum_{i\le j}\beta_i
 \quad(j\ge1).
\end{equation}
In particular $q(x)\ge q(y)$ if $x\leLR y$ in this range.

We need a further part of Geck's relative cell theorem \cite[Lemma~4.3, Theorem~5.11 and Corollary~5.12]{GeckRelative}. Put $J_q=\mathfrak S_q\times\mathfrak S_{n-q}$ and let $a_q=t(s_1t)\cdots(s_{q-1}\cdots s_1t)$ (with $a_0=1$). Each signed permutation with $q$ negative letters has the unique normal form $\alpha_w a_q\sigma_w\beta_w^{-1}$, where $\alpha_w,\beta_w$ are minimal representatives for $\mathfrak S_n/J_q$ and $\sigma_w\in J_q$. If $x\leLR y$ and $q(x)=q(y)$ then $\sigma_x\leLR^{J_q}\sigma_y$. If also $\beta_x=\beta_y$ and $\sigma_x\leL^{J_q}\sigma_y$, then $\sigma_x\beta_x^{-1}$ is below $\sigma_y\beta_y^{-1}$ in the relative left preorder on $\mathfrak S_n$ determined by the parabolic $J_q$, by \cite[Lemma~4.3]{GeckRelative}. Hence $x\leL y$ by \cite[Theorem~5.11]{GeckRelative}. By inversion, equality of the $\alpha$-components and a right comparison of the $\sigma$-components imply $x\leR y$: in the normal form of the inverse, the two coset representatives are interchanged and the middle factor becomes $a_q\sigma_w^{-1}a_q$. Here $a_q^2=1$ and conjugation by $a_q$ preserves the Coxeter system of $J_q$.

For a parabolic character $\chi=\sum_M c_M M$, truncated induction is defined by linearity from irreducibles: it retains the terms $c_M[\operatorname{Ind}_{W_I}^W M:E]E$ with $\mathbf a_{L|_{W_I}}(M)=\mathbf a_L(E)$. Constructible characters are defined inductively, starting with the trivial character of the rank-zero group, by applying truncated induction to constructible characters of proper standard parabolic subgroups and also allowing sign twists of the resulting characters. The irreducible constituents of a constructible character have a common $a$-value, so for a constructible source this is the value used in the truncation. These are the constructible characters of \cite[\S22]{LusztigBook} and \cite{GeckConstructible,GeckConstructibleErratum}, in the $C^-$ convention.

At an integral wall $b=ra>0$, the symbol singles are the entries of multiplicity one in $Z$; the other entries occur twice and belong once to each row. There are $2k+r$ singles for some $k\ge0$, and an irreducible in the family is specified by choosing $k$ singles for the shorter row. Lusztig's constructible characters in this family \cite[\S22]{LusztigBook,PietrahoModules} are indexed by admissible involutions of the ordered singles: equivalently, match $2k$ singles by $k$ noncrossing arcs, leaving $r$ unmatched singles, none under an arc. The support consists of the choices of one endpoint from each arc, with no unmatched single chosen, all with multiplicity one. By P1--P15 for type $B$ (Theorem~\ref{thm:inputs}), Geck's identification of cell and constructible characters \cite[Proposition~6.3]{GeckConstructible,GeckConstructibleErratum}, and the family--cell correspondence \cite[Theorem~2.14]{ChlouverakiSurvey}, these are precisely the left-cell characters and each family is the set of irreducible labels of a two-sided cell. See also \cite[\S3.2]{TangDomino}.

Howse's set $Z_n$ \cite[Definition~5.1 and \S5.2]{Howse} consists of signed words whose positive subword and whose negative absolute-value subword are decreasing. At $b=(n-1)a$, Howse's extended descent set coincides with the ordinary right descent set \cite[Corollary~5.9(ii)]{Howse}. Thus \cite[Lemma~8.3]{Howse} identifies left equivalence within $Z_n$ with equality of ordinary right descent sets. Right equivalence follows by inversion. We write $\mathcal Z_n$ for this same set in Sections~\ref{sec:asymptotic-diameter} and \ref{sec:wall-diameter}.

For the quasisplit parameters $(a,b)=(2,1)$, the folding embedding sends $w$ to the permutation
\[
 \iota(w)=(-w_n,\ldots,-w_1,w_1,\ldots,w_n)
\]
of the ordered alphabet $-n<\cdots<-1<1<\cdots<n$. Left comparison implies ambient left comparison in $\mathfrak S_{2n}$ \cite[\S16.20]{LusztigBook}. For rank zero, the shape of the recording tableau of the standardized signed prefix of length $j$ is the ordinary Robinson--Schensted shape of $(-w_j,\ldots,-w_1,w_1,\ldots,w_j)$ \cite[Theorems~3.3 and 3.14]{BGIL}. Consequently left comparison implies dominance of all such prefix shapes (by parabolic projection), and right comparison implies the same for inverse prefixes. In rank zero and at these parameters the labelled cell classification by domino tableaux, with the $C^-$ label given by \eqref{eq:quotient}, is known \cite{BGIL,PietrahoModules}. We use the usual domino descent rule: if domino $i+1$ of the recording tableau is entirely below domino $i$, then $s_i$ is a right descent \cite{Taskin}.
\subsection{Specialization on a finite set of exponents}\label{subsec:finite-sign}
A group homomorphism to $\ZZ$ can preserve strict positivity on
any prescribed finite subset of the positive cone of a finitely
generated ordered group \cite[Lemma~4.1]{TangDomino}. Applied to
positive differences in a finite set of exponents, it also
separates the exponents. For positive weights the resulting
specialization preserves the KL basis and the supports of the
generator products once the finitely many exponents occurring in
them have been included \cite[Lemma~4.2]{TangDomino}. To control
truncation we shall include the traces for all standard parabolics
as well. Including the differences from zero allows zero generator
weights in this application.

\section{Homological duality and the recursive order}\label{sec:order}

The proof below uses a refinement of the local Ext vanishing and does not require the dominance order to agree with the recursive order. It is independent of the unsigned cellularity and semicontinuity arguments.

\subsection{Homological sign duality}

We use the notation of Section~\ref{subsec:orderprelim}, and work in the local deformation over $R=\CC[[u]]$. Throughout this subsection the types are $A$, open-chamber $B$, or products of them, with positive integral weights. All ordinary irreducibles of these groups are self-dual.

We give the integral form of the duality recalled in
Section~\ref{subsec:O}. For the anti-involution and determinant
twist compare \cite[discussion before Proposition~4.3, (5) and
Remark~4.5]{GGOR}. The deformation is as in \cite[\S2.5]{Losev}
and \cite[proof of Lemma~4.7, p.~26]{TangP}.
\begin{lemma}[Duality of standard extensions]\label{lem:extdual}
There is an exact contravariant equivalence on the standard-filtered subcategory of $\Oo_R$ taking $\Delta_R(U)$ to $\Delta_R(U^\varepsilon)$. In particular,
\begin{equation}\label{eq:extdual}
 \Ext^1_{\Oo_R}(\Delta_R(V),\Delta_R(U))
 \cong\Ext^1_{\Oo_R}(\Delta_R(U^\varepsilon),\Delta_R(V^\varepsilon)).
\end{equation}
\end{lemma}
\begin{proof}
Use the notation of Section~\ref{subsec:O}. Write $H=H_c$, $d=\dim_\CC\mathfrak h$ and $B=\operatorname{Sym}_R(\mathfrak h_R)\rtimes RW$ for the subalgebra generated by the annihilating generators $y\in\mathfrak h_R$ and $W$. Its action on $U_R=R\otimes_\CC U$ has all $y$ acting by zero. Write $\Delta_R(U)=H\otimes_B U_R$. We use the PBW theorem over $R$ and the defining Cherednik relations as in \cite{GGOR}.

The $B$-linear equivariant Koszul resolution of $U_R$ has terms
\[
 B\otimes_{RW}(\bigwedge^j\mathfrak h_R\otimes_R U_R),\qquad 0\le j\le d.
\]
Its differential on $b\otimes(y_1\wedge\cdots\wedge y_j\otimes u)$ is the sum, over $i$, of $(-1)^{i-1}by_i$ tensored with the wedge omitting $y_i$ and $u$. Exactness is ordinary Koszul exactness for the variables of a polynomial ring over $R$: the variables are a regular sequence, and the coefficient module $U_R$ is free. The skew group action is compatible with this differential. PBW, with the annihilating variables placed on the right, makes $H$ free as a right $B$-module. Inducing the resolution therefore gives a finite resolution $P_U^\bullet$ of $\Delta_R(U)$ by
\[
 P_U^{-j}=H\otimes_{RW}(\bigwedge^j\mathfrak h_R\otimes_R U_R).
\]
Each term is finitely generated projective: a finite free $R$-module with $W$-action is projective over $RW$, by averaging an $R$-linear splitting since $|W|$ is invertible in $R$.

Here is an explicit calculation of the dual complex. For a finite free $R$-module $V$ equipped with a $W$-action, evaluation at $1$ identifies
\[
 \Hom_H(H\otimes_{RW}V,H)=\Hom_{RW}(V,H)
       \simeq V^\vee\otimes_{RW}H.
\]
In the last expression $V^\vee$ has the right contragredient action, $(f\cdot w)(v)=f(wv)$. The last isomorphism sends $f\otimes h$ to $v\mapsto |W|^{-1}\sum_{w\in W}f(w^{-1}v)\,wh$; it follows from the averaging projector onto the invariant tensors. In terms of $\Hom_R(V,H)$, the dual differential is the Koszul cochain differential with each $y_i$ acting by left multiplication on the coefficient $H$. The complex of $RW$-maps is the invariant part of that complex. By PBW with the annihilating variables on the left, $H$ is free over their polynomial ring on the left. The cochain Koszul complex thus has cohomology only in degree $d$, with quotient by $\sum_{y\in\mathfrak h_R}yH$ in that degree. Taking $W$-invariants is exact by averaging, so this remains true for the dual $H$-module complex. More precisely, as a right module its top cohomology is
\[
 \Ext^d_H(\Delta_R(U),H)
 \simeq
 (U_R^\vee\otimes_R\det(\mathfrak h_R)^*)\otimes_{RW}
       \left(H/\sum_{y\in\mathfrak h_R}yH\right).
\]
The exterior factor appears from the top Koszul term. This identification is induced by the displayed averaging isomorphism, with all top-degree boundaries being the images of the multiplication maps by the annihilating variables. All computations have used free polynomial modules and the unit $|W|$ over $R$, not division by the deformation parameter.

Let $\theta:H\to H$ be the $R$-linear anti-involution given by $x\mapsto x$, $y\mapsto-y$ and $w\mapsto w^{-1}$. It preserves the group-action relations. The mixed commutator relation is preserved because $\theta([y,x])=[x,-y]=[y,x]$, and its right-hand side is a linear combination of $1$ and the order-two reflections, fixed by inversion. Thus $\theta$ preserves the Cherednik parameters. Convert right modules to left modules through $\theta$. The preceding quotient is then the induced standard with group label $U^\vee\otimes\det(\mathfrak h)^*$. Since the determinant is the Coxeter sign character and $U$ is self-dual, this is $\Delta_R(U^\varepsilon)$. In particular the contravariant derived functor $\mathbb D=\theta_*\operatorname{RHom}_H(-,H)[d]$ has this standard module in degree zero and no other cohomology.

Every module with a finite standard filtration is perfect over $H$: the class of perfect complexes is closed under extensions and the standards have the finite projective resolutions above. The cohomology sequence for $\mathbb D$ applied to a standard filtration shows inductively that it is concentrated in degree zero, is standard-filtered, and sends short exact sequences of such modules to reversed short exact sequences. Bidual evaluation on each finitely generated projective term is an isomorphism; on perfect complexes the two contravariant shifts cancel and $\theta^2=1$. This proves biduality and hence contravariant equivalence on the standard-filtered exact category. Its short exact sequences are the ambient ones. Since every extension of two standards has a standard filtration, reversal of extensions by this equivalence is a bijection on their Yoneda classes, and respects Baer addition. It gives \eqref{eq:extdual}.
\end{proof}

\subsection{A direct source construction for a horizontal corner}

The existence of a truncated source for one of a pair of sign-twisted labels also has a simple noncritical combinatorial explanation. We record this weaker assertion separately, since the induction below needs the more precise inequality selecting the source in Section~\ref{subsec:orderprelim}.

\begin{proposition}\label{prop:corner-source}
For a noncritical integral type $B$ weight, put $b/a=r+\delta$, $0<\delta<1$. If the shape of the ordinary label $U=q_r(\lambda)$ has a removable horizontal domino, $U$ has a proper multiplicity-one truncated source and is its unique constituent of smallest $a$-value. In particular at least one of $U,U^\varepsilon$ has such a source.
\end{proposition}
\begin{proof}
Suppose the horizontal corner is in row $i$. Take beta numbers of length $2N+r+1$, with $N$ sufficiently large, and use the charged symbol
\[
 Z=\{\alpha_j+N+r-j+\delta:1\leq j\leq N+r\}
 \cup\{\beta_j+N-j:1\leq j\leq N\},\qquad(\alpha,\beta)=q_r(\lambda).
\]
Take $N$ larger than the lengths of both quotient components. For beta-set length $2N+r+1$ the even runner has $N+r+1$ entries and the odd runner $N$ entries, as is seen first for the staircase core and then by adding dominoes. Their entries before division by two and staircase subtraction are respectively $2(\alpha_j+N+r+1-j)$ for $1\le j\le N+r+1$, and $2(\beta_j+N-j)+1$ for $1\le j\le N$. The last even entry is $0$. Thus at $\delta=1/2$ the beta set consists of $2z+1$ for $z\in Z$ and the additional entry $0$. Its gap at the cut after the first $i$ entries is at least three, since $\lambda_i-\lambda_{i+1}\geq2$. At any $0<\delta<1$ the order of symbol entries is unchanged, and the gap at this cut is strictly greater than one: it is either an integer at least two, or an integer plus or minus $\delta$ whose value at $1/2$ is at least $3/2$. Lower the $i$ largest symbol entries by one. This is the symbol of the partition obtained by subtracting two squares from each of the first $i$ rows; these are removed as horizontal dominoes starting from row $i$ and moving upwards. Thus the source has size $n-i$ and the same core.

For the decreasing list $z_1,\ldots,z_k$ of symbol entries put $n(Z)=\sum_{j=1}^k(j-1)z_j$. The Schur symbol formula of \cite[Definition~3.8 and Proposition~7.2]{GISymbol} gives $\mathbf a_L(U)=a(n(Z)-n(Z_{\varnothing}))$, with $Z_{\varnothing}$ the empty-bipartition symbol. By the two-colour Pieri rule \cite[Lemma~7.6]{GISymbol}, inducing from the source on $B_{n-i}$ with the sign on $\mathfrak S_i$ raises $i$ admissible entries by one, with multiplicities one. For the following minimum argument compare \cite[p.~32]{TangP} and the truncation rule of Section~\ref{subsec:combinatorial-inputs}. Since $n(Z)$ is the sum of the pairwise minima of entries, raising any $i$ entries increases it by at least $\binom{i}{2}$, with equality exactly when the $i$ largest entries are raised: a mixed pair with a raised entry below an unraised entry contributes strictly positively. All entries are distinct in an open chamber, so the minimizing constituent is unique. The amount $a\binom{i}{2}$ is the $a$-value of the sign on $\mathfrak S_i$. This gives the desired proper truncated source. Every noncore partition has a removable domino, and if it is vertical, transposition gives a horizontal corner for the sign-twisted label. The last assertion follows.
\end{proof}

\subsection{Ext vanishing for the recursive order}

\begin{lemma}[Spectral vanishing over the deformation ring]\label{lem:product-ext}
For the indicated positive type $A$ and noncritical type $B$ categories, including their finite products, the vanishing \eqref{eq:spectral-ext} holds over $R$.
\end{lemma}
\begin{proof}
The product case and the vanishing over $R$, including self-extensions,
are recorded in \cite[Lemma~4.6 and the following discussion,
pp.~24--25]{TangP}. With the Schur valuation denoted here by
$\mathbf a_L$, this is \eqref{eq:spectral-ext}.
\end{proof}

\begin{lemma}[Proper sources in type A]\label{lem:typeA-source}
Let $W=\mathfrak S_m$, $m\ge2$, with simple-reflection weight $a>0$. If the label $V$ satisfies $\mathbf a_L(V)\le\mathbf a_L(V^\varepsilon)$, it admits a proper standard parabolic truncated source of multiplicity one whose other induced constituents have strictly larger $a$-value.
\end{lemma}
\begin{proof}
Write $\lambda\vdash m$ for $V$ and put
$n(\lambda)=\sum_{j\ge1}(j-1)\lambda_j$. Thus
$\mathbf a_L(V)=a\,n(\lambda)$ and $V^\varepsilon$ has shape
$\lambda^\top$. For induction from all column lengths see
\cite[\S22.4(a) and part (a) of the proof of Lemma~22.5]{LusztigBook}
and \cite[Example~2.11]{GISymbol}. We need only two blocks.
The single column is excluded since
$n(1^m)=\binom m2>n(m)=0$. Delete the first column of height
$i<m$ to obtain $\nu$. Induce $\nu\boxtimes\sgn$ from
$\mathfrak S_{m-i}\times\mathfrak S_i$. Pieri gives each vertical
$i$-strip once. Its contribution to $n(-)$ is the sum of $j-1$
over its rows, uniquely minimized at $\binom i2$ on the first $i$
rows. These rows recover $\lambda$, and the minimum times $a$
is exactly the sign value required for truncation.
\end{proof}

For a nontrivial direct product of the indicated types, the representation $a$-values are additive. If the inequality holds for the product label, it holds for at least one nontrivial factor. Choose a proper source in that factor (by Lemma~\ref{lem:typeA-source} or Tang's proper-source theorem recalled in Section~\ref{subsec:orderprelim}) and retain the other factors in the parabolic. The resulting source has the same uniqueness and strictness properties.

\begin{theorem}[Induction-order vanishing]\label{thm:GeckExt}
For the deformed categories of positive integral weights of type $A$, noncritical type $B$, and their products, as in Section~\ref{subsec:orderprelim},
\begin{equation}\label{eq:GeckExt}
 U\not\preceq_L V\quad\Longrightarrow\quad
 \Ext^1_{\Oo_R}(\Delta_R(V),\Delta_R(U))=0.
\end{equation}
\end{theorem}
\begin{proof}
We induct on the total Coxeter rank; the trivial group is immediate. Write $a(E)=\mathbf a_L(E)$ in this proof. First assume $a(V)\leq a(V^\varepsilon)$. By the truncated-source assertion, choose a proper standard parabolic $W_I$ and an irreducible $M$ of $W_I$ with $M\rightsquigarrow_L V$, such that $V$ has multiplicity one in $\operatorname{Ind}_{W_I}^W M$ and all other constituents $G$ have $a(G)>a(V)$. By the deformed parabolic branching rule of Section~\ref{subsec:orderprelim}, the induced object $P=\operatorname{Ind}\Delta_R(M)$ is standard-filtered with precisely those labels and multiplicities. The spectral vanishing \eqref{eq:spectral-ext} permits moving the unique $\Delta_R(V)$ factor to the top: whenever it is immediately below a $\Delta_R(G)$ factor, the intervening extension of $\Delta_R(G)$ by $\Delta_R(V)$ splits since $a(G)>a(V)$. Hence there is a short exact sequence
\begin{equation}\label{eq:standardquot}
 0\longrightarrow K_V\longrightarrow P\longrightarrow\Delta_R(V)\longrightarrow0
\end{equation}
with the kernel standard-filtered. Every kernel factor $\Delta_R(G)$ satisfies $G\preceq_L V$, by the recursive order definition with the same source $M$ on both sides. In particular if $U\not\preceq_L V$, none of the factors has label $U$. The generic fibre of $\Oo_R$ is split semisimple; since the target is free over $R$, this implies $\Hom(K_V,\Delta_R(U))=0$. The long exact sequence of \eqref{eq:standardquot} then injects the group in \eqref{eq:GeckExt} into $\Ext^1_{\Oo_R(W)}(P,\Delta_R(U))$.

The latter group is isomorphic, by exactness and adjunction of the parabolic functors \cite{BE}, \cite[\S4.2]{TangP}, to
\begin{equation}\label{eq:parExt}
 \Ext^1_{\Oo_R(W_I)}(\Delta_R(M),\operatorname{Res}\Delta_R(U)).
\end{equation}
The restricted object has a standard filtration with factors $\Delta_R(N)$ for ordinary restriction constituents $N$. Such an $N$ cannot satisfy $N\preceq_{L|_I}M$, since $U$ occurs in $\operatorname{Ind} N$ by Frobenius reciprocity and $M\rightsquigarrow_L V$; these conditions would imply $U\preceq_L V$. The lower-rank induction hypothesis therefore gives $\Ext^1(\Delta_R(M),\Delta_R(N))=0$ for every standard factor. Iterating the long exact sequences of the restricted standard flag proves that \eqref{eq:parExt} vanishes. This proves the assertion in the first case.

Next suppose $a(V)>a(V^\varepsilon)$ but $a(U^\varepsilon)\leq a(U)$. The negated comparison $V^\varepsilon\not\preceq_L U^\varepsilon$ follows from the sign reversal property of the order. The first case applied to the reversed sign-twisted pair, together with Lemma~\ref{lem:extdual}, proves the assertion. The only remaining case has $a(V)>a(V^\varepsilon)$ and $a(U^\varepsilon)>a(U)$. If the group in \eqref{eq:GeckExt} were nonzero then \eqref{eq:spectral-ext} would give $a(V)<a(U)$, whence
\[
 a(V^\varepsilon)<a(V)<a(U)<a(U^\varepsilon).
\]
By \eqref{eq:spectral-ext} the dual extension group is zero, contrary to Lemma~\ref{lem:extdual}. This exhausts the cases and completes the induction.
\end{proof}

\begin{example}
For $\mathfrak S_5$ and $\lambda=(3,2)$, take $i=2$ and $\nu=(2,1)$. Induction of $\nu\boxtimes\sgn_{\mathfrak S_2}$ has the unique minimum $a$-value at $\lambda$, because $n(3,2)=2=n(2,1)+1$. This illustrates the source construction of Lemma~\ref{lem:typeA-source}.
\end{example}

\section{Original coordinate ideals in open chambers}

\subsection{Lifting original coordinate extensions}

\begin{lemma}[Lifting a coordinate cell extension]\label{lem:lift}
In the noncritical type $B$ categories of Section~\ref{subsec:O}, suppose that $0\to M_1\to M\to M_2\to0$ is a short exact sequence of consecutive factors of an original $C^+$ coordinate cell flag, with generic irreducible labels $E_1,E_2$ for the two cell factors. Over $R$ it is isomorphic, as a short exact sequence, to the $F_R$-image of an extension of $\Delta_R(E_2\otimes\sgn)$ by $\Delta_R(E_1\otimes\sgn)$.
\end{lemma}
\begin{proof}
The coordinate exactness and flag lifting in
\cite[proof of Lemma~4.8, pp.~27--29]{TangP} apply to this
two-factor subquotient. Under (K1)--(K2) the end terms lift to
the two standards with the displayed sign twists. Their extension
is in the extension-closed image of the enlarged cover. Apply the
inverse exact equivalence there, as in Section~\ref{subsec:O}. Applying the
idempotent of the regular summand recovers the original inclusions
and quotient maps.
\end{proof}

\subsection{A coordinate splitting criterion}

\begin{lemma}[Coordinate splitting]\label{lem:coordinate}
Let $0\to V_\mu\to M\to V_\lambda\to0$ be two consecutive original $C^+$ coordinate cell factors of distinct generic irreducible labels, and assume the extension splits over the completion at every root of unity. Assume also that all nonzero roots of the Schur elements are roots of unity. Then the complement of $V_\mu$ spanned by the other KL coordinates of $M$ is a Hecke submodule over $\CC[v,v^{-1}]$. In particular the two consecutive cell factors can be interchanged in the original coordinate filtration.
\end{lemma}
\begin{proof}
We apply the projection argument of
\cite[proof of Lemma~4.8, p.~29]{TangP}, recalled in
Section~\ref{subsec:O}. The generic projection onto $V_\mu$ is unique
since the labels are distinct. Local splitting makes it regular at
roots of unity. The Schur-element hypothesis gives regularity at
every other nonzero finite point. Its Laurent matrix is therefore
bar invariant by uniqueness. For real $v>1$ it is the orthogonal
projection for \eqref{eq:traceform}, whose quotient Gram matrix tends
to the identity at infinity. Boundedness and bar invariance force
the Laurent matrix to be constant, hence equal to the limiting
coordinate projection. Its kernel is the required complement.
\end{proof}

\begin{example}
The two-factor situation of Lemma~\ref{lem:coordinate} has a basis whose first group spans the lower submodule. An action matrix is then of the form $\begin{psmallmatrix}A(v)&B(v)\\0&D(v)\end{psmallmatrix}$. Local splitting by itself gives no reason for $B(v)$ to vanish in this basis. The bar and Gram arguments force the unique generic projection to be $\begin{psmallmatrix}I&0\\0&0\end{psmallmatrix}$, and its commutation with every action matrix gives $B(v)=0$. This is why the conclusion concerns the original KL basis rather than merely an isomorphic filtration.
\end{example}

\subsection{Coordinate ideals for the recursive order in open chambers}

\begin{theorem}\label{thm:openorder}
For positive integral weights in a noncritical type $B$ chamber,
\[
 U\leLR V\quad\Longleftrightarrow\quad U\preceq_L V.
\]
\end{theorem}
\begin{proof}
By the domino classification, the two-sided cell labels for $C^-$ are the individual irreducibles. The forward result of Geck in Section~\ref{subsec:orderprelim} ensures that $\preceq_L$ is a partial order in this chamber: mutual comparison would put the labels in one KL two-sided cell, hence they would coincide.

We adapt the adjacent interchanges of
\cite[proof of Lemma~4.8]{TangP} to a lower set of the recursive
order. The new splitting input is Theorem~\ref{thm:GeckExt}.
Let $D_0$ be any lower set for $\preceq_L$. In the open chamber each two-sided cell has one generic irreducible label, so Geck's known inclusion in the KL order makes the recursive order antisymmetric. Choose a linear extension of this partial order with $D_0$ as an initial segment. Begin with an original $C^+$ coordinate left-cell filtration of the regular module. If two adjacent factors, the lower one of $C^-$ label $U$ and the upper one of label $V$, appear in the reverse of the desired order, then $U\not\preceq_L V$. Their $C^+$ labels are $U^\varepsilon,V^\varepsilon$. At every stage of the sorting, the factors retain their original cell modules: a coordinate filtration by entire cells has on each successive quotient precisely the structure constants with both indices in that cell, independently of the order of the other cells. The local recognition theorem of Tang identifies them with $F_R\Delta_R(U)$ and $F_R\Delta_R(V)$, respectively, not with standards whose labels have been twisted twice. The two-step coordinate extension is the $F_R$-image of a standard extension by Lemma~\ref{lem:lift}. Theorem~\ref{thm:GeckExt} splits that standard extension at every root-of-unity completion. Lemma~\ref{lem:coordinate} applies to this splitting: its proof uses only distinct generic labels and local splitting, not a dominance condition. It follows that the two original coordinate factors may be interchanged, still using their original basis vectors. Repeating the interchange gives a coordinate filtration sorted by the chosen extension of $\preceq_L$.

Therefore the span of the original basis vectors with labels in $D_0$ is a left ideal. It is stable under $*$ since the labels are two-sided cell labels, hence is a two-sided ideal. The sign change \eqref{eq:dagger} gives the same coordinate assertion for $C^-$ and the stated labels. Take $D_0=\{U:U\preceq_L V\}$. Every two-sided KL predecessor of the cell of $V$ must remain in its coordinate ideal. This proves the converse of Geck's inclusion.
\end{proof}

\begin{remark}
The distinction between this order and dominance is substantial. Geck--Iancu \cite[Remark~7.12]{GISymbol} exhibit a noncritical type $B_5$ comparison in symbol dominance which is not in the recursive induction order. Tang \cite[Remark~5.1]{TangDomino} exhibits the failure of the reverse of the ordinary domino-shape dominance implication for the KL order. These examples concern the stronger preorder comparison, not cellularity. Theorem~\ref{thm:openorder} supplies the more restrictive order directly, without equating it with dominance.
\end{remark}

\section{Specialization to walls}\label{subsec:orderspecialization}

We extend the wall-specialization argument for spectral threshold ideals in Tang \cite[Lemma~4.10]{TangP} to arbitrary recursive lower sets. The two-parameter triangular deformation and the Rouquier-integral projector method come from that argument. The additional conclusions here are preservation of the coordinate index set and applicability to lower sets of the recursive order, with arbitrary finite Coxeter groups and nonnegative integral limiting weights.

\begin{proposition}[Specialization of coordinate ideals]\label{thm:orderspec}
Let $W$ be a finite Coxeter group, and let $L_0,L_1$ be integral weights such that $L_0$ and $L_N=NL_0+L_1$ are nonnegative for all sufficiently large integers $N$. Let $D_0$ be a lower set of $\preceq_{L_0}$. If the generic ideal indexed by $D_0$ has an original KL coordinate basis at $L_N$ for all sufficiently large $N$, then the corresponding ideal at $L_0$ is coordinate with the same index set. In particular, when this coordinate property holds for every recursive lower set at $L_N$, one has $\leq_{LR}^{L_0}\subseteq\preceq_{L_0}$.
\end{proposition}
\begin{proof}
First consider the recursive order. The cyclotomic factorization of Schur elements gives, on every standard parabolic and for every label $E$,
\begin{equation}\label{eq:acont}
 \lim_{N\to\infty}\frac{\mathbf a_{L_N}(E)}{N}=\mathbf a_{L_0}(E).
\end{equation}
Indeed, the lowest degree of a cyclotomic factor of a parameter monomial is a continuous piecewise-linear function of that monomial's exponent. The monomial prefactor is linear in the weights. When a parameter monomial becomes constant on the wall its cyclotomic factor is a nonzero constant: a zero factor would contradict generic semisimplicity at the limiting weights. Thus the degree formula is continuous also on the walls. Ordinary induction multiplicities are independent of the weight. If a possible equality of $a$-values in the definition of $M\rightsquigarrow_L E$ fails for $L_0$, then \eqref{eq:acont} makes it fail for all sufficiently large $N$. There are only finitely many such comparisons on the standard parabolics, so all truncated inductions for large $N$ are among the truncated inductions for $L_0$. Induction on rank in the definition of the recursive order gives
\begin{equation}\label{eq:orderinclusion}
 \preceq_{L_N}\ \subseteq\ \preceq_{L_0}\qquad(N\text{ sufficiently large}).
\end{equation}

By \eqref{eq:orderinclusion}, the chosen set $D_0$ is also a $\preceq_{L_N}$ lower set. Its generic ideal, the sum of the blocks for these labels, has an original $C^-$ coordinate basis at $L_N$ by the premise of the proposition. To lift this statement, use two variables $v,t$ and the lexicographically ordered weight $(L_0,L_1)$, with $L_0$ as first coordinate. The KL basis and the generator multiplications of this finite algebra have finite Laurent supports. The specialization $v=z^N,t=z$ identifies its basis with the $L_N$ basis and is injective on every support of the finite coefficient polynomials for sufficiently large $N$. In particular the coordinate ideal corresponding to $D_0$ for such a specialization lifts to a coordinate two-sided ideal $I^{v,t}$ over $\ZZ[v^{\pm1},t^{\pm1}]$: take the span of the identical subset of two-variable basis coordinates, and apply the injectivity on coefficients to their zero outputs outside that subset.

To determine the labels, augment the lifted free coordinate ideal at $(v,t)=(1,1)$. Its two-sided ideal property is preserved, and its inclusion into the regular algebra remains injective because the coordinate basis extends to an integral basis of the algebra. The two specializations $(v,t)=(z^N,z)$ and $(v,t)=(v,1)$ followed by augmentation at $z=1$ or $v=1$ give exactly the same ordinary $\CC W$-module, including its action. By the Tits deformation theorem in its character form (see Section~\ref{subsec:orderprelim}), the generic characters along both one-variable specializations have the same multiplicities under their ordinary labels. Along the first specialization those multiplicities are the full block multiplicities for $D_0$ and zero otherwise. Hence the ideal specialized at $t=1$ also has generic label set exactly $D_0$. This avoids any assumption of splitting over $\QQ(v)$.

Under $t=1$, the two-variable negative-convention basis specializes to a bar-invariant basis whose nonleading standard coefficients have nonnegative $v$-exponents: the leading component of a lexicographically positive exponent cannot be negative. The wall basis $C_w^{0,-}$ also has this triangular property, with strictly positive exponents. Their transition matrix and its inverse are unitriangular over $\ZZ[v]$, and are fixed entrywise by the bar operation because both bases are bar invariant. A polynomial in $v$ fixed by $v\mapsto v^{-1}$ is constant. Thus their transition is a constant integral matrix. Consequently the specialized ideal $I^{v,1}$, in the wall KL coordinates, is a fixed rational subspace, with generic label set $D_0$.

To show that it is a coordinate subspace, let $e_{D_0}=\sum_{U\in D_0}e_U$ be the sum of the wall central idempotents. Since $D_0$ is a lower set it is a union of Lusztig families. Formula \eqref{eq:blockhyp} gives $e_{D_0}\in\Hh_{\mathcal R_F}$. At every $0<v<1$ the specialized algebra is semisimple: the form \eqref{eq:traceform} is positive definite and the regular representation is closed under adjoints. The specialized central idempotent is the identity on its two-sided summand and zero on the complementary summand. By the orthogonal-complement argument following \eqref{eq:traceform}, it is self-adjoint and acts by the orthogonal projection onto that summand. For each wall coordinate define
\[
 f_w(v)=\tau(e_{D_0}C_w^{0,-}(C_w^{0,-})^*).
\]
The Gram form in wall $C^-$ coordinates tends to the Euclidean form as $v\to0^+$, even when some generator weights vanish. Its projected subspace is the fixed rational subspace just identified: the coordinate basis after the constant unitriangular transition remains independent for all $v>0$, and its identity with the image of $e_{D_0}$ persists since the idempotent is regular there and the rank is constant. If $M$ is a constant rational matrix of full column rank spanning this subspace and $G(v)$ is the real Gram matrix, the projector is $M(M^\top G(v)M)^{-1}M^\top G(v)$; thus it converges to the Euclidean projector $p=M(M^\top M)^{-1}M^\top$. Hence $f_w(v)$ converges to its diagonal entry $p_{ww}$, a rational number in $[0,1]$.

But $f_w(v)\in\mathcal R_F$, whose elements have expansions at zero with coefficients in $\mathcal O_F$ and only finitely many negative powers: each inverted $v^m-1$ has constant term $-1$ and an integral power-series inverse. Boundedness removes all negative powers. The limit is therefore an algebraic integer. Its rationality forces $p_{ww}\in\{0,1\}$. For a Euclidean orthogonal projector, $p_{ww}=\|pe_w\|^2$. A zero entry gives $pe_w=0$; an entry one gives $pe_w=e_w$, since the complementary projection has norm zero on $e_w$. Hence $p$ is a coordinate projector. This proves that the wall generic ideal with label set $D_0$ has a basis of original wall KL coordinates. Moreover its index set is identical to the lifted index set: the unitriangular transition has diagonal $1$, so every lifted index lies in the wall index set, and the two sets have equal cardinality by preservation of rank.

Finally, a two-sided coordinate ideal is a union of whole two-sided cells, by closure under the generating preorder arrows. In the generic semisimple algebra the labels of this union are exactly the irreducibles afforded by the corresponding two-sided cell subquotients. If the coordinate property holds at $L_N$ for every recursive lower set, take at the wall the principal recursive lower set of a label $V$. Any wall KL predecessor $U$ belongs to that set. This proves $\leLR\subseteq\preceq_{L_0}$.
\end{proof}

\begin{example}
The integrality argument in the proof cannot be replaced by rationality. For example, the rational line $\QQ(1,1)$ in $\QQ^2$ has Euclidean projector with diagonal entries $1/2,1/2$, so it is not a coordinate subspace. The Rouquier-ring condition rules out exactly this type of fractional diagonal in the zero-limit projector, even though an ordinary block projection may have rational-function denominators before taking the limit.
\end{example}

\subsection{Finite-support specialization}

\begin{lemma}[Finite sign-preserving specialization]\label{lem:specialize}
Let $G$ be the subgroup of a totally ordered abelian group generated by finitely many elements. Given a finite subset $F\subset G_{>0}$, there is a homomorphism $\phi:G\to\ZZ$ with $\phi(f)>0$ for every $f\in F$.
\end{lemma}
\begin{proof}
If $F=\varnothing$, take $\phi=0$. Otherwise apply
\cite[Lemma~4.1]{TangDomino}.
\end{proof}

\subsection{All finite Coxeter systems}

\begin{theorem}[Geck's Conjecture~2.12]\label{thm:geck}
For every finite Coxeter system and nonnegative weight function into a totally ordered abelian group, the recursive induction order $\preceq_L$ equals the two-sided KL order on ordinary irreducibles.
\end{theorem}
\begin{proof}
First take strictly positive integral weights. The noncritical type $B$ case is Theorem~\ref{thm:openorder}. At $b=ra>0$ with $a>0$, take $a_N=Na$, $b_N=Nb+1$. For large $N$ the ratio is nonintegral and positive, so Theorem~\ref{thm:openorder} supplies the coordinate property at $L_N$ for every recursive lower set. Proposition~\ref{thm:orderspec} gives $\leq_{LR}\subseteq\preceq_L$ at the wall; the reverse inclusion is Geck's forward implication.

The only other finite irreducible systems with genuinely unequal positive weights are $F_4$ and even dihedral type, which, together with the equal-parameter cases, are covered by Geck's results in \cite[Examples~3.5--3.6 and Theorem~4.11]{GeckOrder}. For a product, the Hecke algebra and KL basis are tensor products and the two-sided preorder is coordinatewise; the recursive order has the identical product property \cite[Remark~2.8]{GISymbol}. This treats every finite system with strictly positive integral weights.

If $L_0$ is nonnegative integral, put $L_N(s)=NL_0(s)+1$ for all $s\in S$. These are positive integral weight functions because the value added is constant on the conjugacy classes of simple reflections. The strictly positive integral case just proved supplies the coordinate property at $L_N$. Proposition~\ref{thm:orderspec}, using \eqref{eq:blockhyp} at $L_0$, proves $\leLR^{L_0}\subseteq\preceq_{L_0}$. The known inclusion of Geck applies to nonnegative weights, including this boundary; hence equality holds here as well.

We use the support-preserving step of
\cite[Lemma~4.2]{TangDomino} with two additions. Generator weights
may vanish, and we have to preserve all parabolic trace supports.
For a general ordered parameter group, let $G$ be the finitely generated subgroup generated by the values $L(s)$. This is a free abelian group, and it suffices to work over $A_G=\CC[G]$. In each standard parabolic, including $W$ itself, consider all the following finite supports: the exponents of the KL basis coefficients, the exponents of their generator-multiplication coefficients, and the exponents in the generic irreducible traces $\operatorname{tr}_{E_v}(T_w)$. The traces lie in $A_G$ as recalled in Section~\ref{subsec:orderprelim}. Form the finite set of all positive differences of exponents in their union enlarged by $0$ and the values $L(s)$. Apply Lemma~\ref{lem:specialize} to choose $\phi:G\to\ZZ$ positive on this set. Write $z$ for the new indeterminate and specialize $v^g\mapsto z^{\phi(g)}$. Then $L'=\phi L$ is a nonnegative integral weight; the nonzero values of $L$ remain positive. The map preserves the sign of each relevant exponent and is injective on the union of all relevant supports.

The specialized KL basis satisfies the original bar and triangularity conditions at $L'$ and is therefore the KL basis at $L'$ by uniqueness. The injectivity on the generator-multiplication supports gives identical zero and nonzero coefficients, so all element preorders are preserved. To justify the ordinary labels, use the specialization of the coordinate cell modules: each retains its basis, and specializing all parameters to $1$ before or after $\phi$ gives the identical ordinary module, since the two augmentations commute. This preserves the preorder on ordinary irreducibles.

We also check the generic traces used to define truncation. Let $\widehat A_G$ be the completion of $A_G$ at its augmentation ideal, a power series ring in $\operatorname{rank}G$ variables over $\CC$. The completed Hecke algebra is finite free with special fibre $\CC[W]$. It is a product of full matrix algebras over $\widehat A_G$, with blocks labelled by the corresponding blocks of $\CC[W]$. Indeed, a full set of orthogonal diagonal matrix idempotents of the special fibre lifts through the complete maximal-ideal filtration. Each Peirce space of the lifted idempotents is a direct summand of a finite free module, hence free; its rank equals the dimension of the corresponding residue Peirce space. Distinct blocks have zero intervening Peirce spaces, and within a block all Peirce spaces have rank one. Choose generators of $e_i\Hh e_1$ and $e_1\Hh e_i$ lifting the elementary matrices. Their products are units times $e_i,e_1$; normalization makes them mutual inverses in the corresponding corners, and their products give matrix units for the entire block. The same argument works for every parabolic. Thus the lifted traces are precisely the generic traces with the Tits labels determined at the augmentation.

The map $\phi$ extends to the complete local rings $\widehat A_G\to\CC[[z-1]]$, since every $v^g-1$ maps into the maximal ideal. Base change of the matrix units identifies the specialized traces with the generic traces for $L'$, with the same ordinary labels. Injectivity on the trace supports and preservation of the order of their exponents now give
\[
 \mathbf a_{L'}(E)=\phi(\mathbf a_L(E))
\]
in $W$ and in every parabolic, with all comparisons and equalities between the relevant $a$-values preserved. Ordinary induction multiplicities do not depend on the parameters. Hence truncation and the recursive preorder are preserved by induction on rank. Applying the integral result for $L'$ proves the desired equality for $L$.
\end{proof}
\begin{example}[An ordered group of rank two]
Let $\ZZ^2$ have lexicographic order and take $a=(0,1)$, $b=(1,0)$.
On the box $\{(i,j): |i|,|j|\leq h\}$ with $h\geq1$, the map
$\phi(i,j)=(2h+1)i+j$ separates entries and preserves their order.
Indeed the largest possible change in the second coordinate is
$2h$. Thus all exponents in this box can be compared using the
integer weights $1$ and $2h+1$. The positive element $(1,-2h-2)$
has negative image, which explains the finite-support condition.
\end{example}

\section{Coordinate intersections and alternating paths}\label{sec:paths}
We work over a splitting field $K$ of the generic Hecke algebra, using the $C^-$ labels throughout this section. The classical cell-character inner-product formula for intersections of left and right cells \cite[Proposition~1.7]{BonnafeGeckInvolutions}, \cite[Corollary~3.9]{GeckFS} is the cell-level case of the coordinate ideal calculation below; the additional point here is that it also controls intersections of principal lower and upper sets, and hence lengths of preorder paths. If $S$ is a left-preorder lower set, let $m_E^L(S)$ be the multiplicity of $E$ in its coordinate left ideal; define $m_E^R(T)$ similarly for right lower sets, using the anti-involution $*$ to label right modules. For upper sets, multiplicities refer to the quotient by the complementary lower ideal. In particular all these multiplicities are nonnegative.

\begin{proposition}[Coordinate intersection formula]\label{prop:intersection}
If $S$ is a left lower set and $T$ is a right lower or right upper set, then
\[
 |S\cap T|=\sum_{E\in\Irr(W)}m_E^L(S)m_E^R(T).
\]
For left cells $\Gamma,\Delta$, in particular,
\[
 |\Gamma\cap\Delta^{-1}|=\langle\chi_\Gamma,\chi_\Delta\rangle_W.
\]
\end{proposition}
\begin{proof}
For nonnegative integral weights use
\cite[\S3, Corollary~3.9]{GeckFS}. The support specialization in
the proof of Theorem~\ref{thm:geck} preserves both the cells and
their ordinary characters, so the formula applies to ordered
weights as well. Write $S$ as a union of left cells $\Gamma$ and
$T$ as a union of right cells $\Delta^{-1}$. The formula for
individual cells gives
\[
 |S\cap T|=\sum_{\Gamma,\Delta}
      \langle\chi_\Gamma,\chi_\Delta\rangle_W .
\]
For a lower set these characters add along a coordinate cell flag.
For an upper set use the quotient flag by the complementary lower
ideal. Expanding the two character sums in irreducibles gives the
asserted multiplicities.
\end{proof}

For $\epsilon\in\{L,R\}$, let $\Gamma_\epsilon(u)$ denote the $\epsilon$-cell containing $u$. Write $\Sigma_\epsilon(u)$ for the set of ordinary irreducible labels occurring in its character, using the character of the left cell $\Gamma_R(u)^{-1}$ on the right. Define
\[
 A_\epsilon(y)=\bigcup_{u\leq_\epsilon y}\Sigma_\epsilon(u),\qquad
 B_\epsilon(x)=\bigcup_{x\leq_\epsilon u}\Sigma_\epsilon(u).
\]
For the fixed weight $L$, define a reflexive relation $\mathscr Q_W$ on $\Irr(W)$ by $F\mathrel{\mathscr Q_W}E$ if some $u\leL v$ have $F\in\Sigma_L(u)$ and $E\in\Sigma_L(v)$. By inversion the same definition uses right comparisons. The zeroth power of a relation denotes equality; positive powers denote relational composition.

\begin{theorem}[Support criterion]\label{thm:support-path}
Fix $k\ge2$ and a sequence of alternating sides $\epsilon_1,\ldots,\epsilon_k\in\{L,R\}$. A path
\[
 y=y_0\geq_{\epsilon_1}y_1\geq_{\epsilon_2}\cdots
              \geq_{\epsilon_k}y_k=x
\]
exists if and only if there are $E\in A_{\epsilon_1}(y)$ and $F\in B_{\epsilon_k}(x)$ with $F\mathrel{\mathscr Q_W^{\,k-2}}E$.
\end{theorem}
\begin{proof}
For $k=2$ the intermediate element must belong to a principal lower set on one side and a principal upper set on the other. Proposition~\ref{prop:intersection} gives precisely the intersection of the two supports. More generally, saturate a lower set $S$ on one side by all downward comparisons on the other side. An element belongs to the saturation exactly when the opposite upper set meets $S$; the proposition detects this by a common irreducible. The support of the saturated set on its new side is exactly the $\mathscr Q_W$-image of the support of $S$: necessity follows by choosing a point of intersection and its two cells, and sufficiency follows by intersecting the coordinate ideal for $S$ with the cell of the upper witness to $\mathscr Q_W$ on the opposite side (subtract the strict lower ideal from the principal lower ideal in Proposition~\ref{prop:intersection}). The resulting element of $S$ is equivalent on that side to the witness, so the entire lower witness cell lies in the saturation. Iterating this operation $k-2$ times and applying the two-set intersection criterion at the last step proves the assertion.
\end{proof}

Let $\delta(W,L)$ be the maximum of the directed distances in the relation $\mathscr Q_W$, over pairs of irreducibles comparable in its reflexive transitive closure. Its closure equals the two-sided preorder on irreducible labels. Indeed, one direction follows by definition. For the reverse direction choose left cells $\Gamma_F,\Gamma_E$ carrying the given labels $F,E$ and choose elements in $\Gamma_F\cap\Gamma_F^{-1}$ and $\Gamma_E\cap\Gamma_E^{-1}$, respectively. These intersections are nonempty by Proposition~\ref{prop:intersection}. An alternating path between the chosen elements gives a chain of $\mathscr Q_W$ comparisons, selecting at each junction a common label of its left and right cells by the same proposition. The endpoints have the required labels on both sides.

\begin{corollary}\label{cor:distance-bounds}
For a finite Coxeter group with nonnegative weights,
\[
 \delta(W,L)\le D(W,L)\le\delta(W,L)+2
                 \le|\Irr(W)|+1.
\]
\end{corollary}
\begin{proof}
For the first bound, take any comparable labels $F,E$ and choose cells and representatives as in the preceding construction. If the representatives are distinct, a shortest alternating path projects to a $\mathscr Q_W$ path of at most the same length. If they coincide and $F=E$, the label distance is zero. If they coincide and $F\ne E$, their common cell support gives $F\mathrel{\mathscr Q_W}E$, so the label distance is one. In this case $W$ is nontrivial and $D(W,L)\ge1$ (a positive-length group has at least two distinct elements comparable in the two-sided preorder, by length-additive multiplication). Thus the first bound holds in every case. For the second, choose any common label of the two cells of $y$, and similarly for $x$. Their two-sided comparison gives a $\mathscr Q_W$ path of length at most $\delta(W,L)$. Theorem~\ref{thm:support-path}, with two more comparisons, gives the desired bound. A shortest directed path on the irreducibles has no repeated vertex, giving the last inequality.
\end{proof}

\begin{example}[One change of side in $\mathfrak S_3$]
At equal positive weights there are two standard tableaux of shape
$(2,1)$. Write $A=12/3$ and $B=13/2$, where the slash separates
successive rows. The two-sided cell of this shape is
\[
 \begin{array}{c|cc}
 P\backslash Q&A&B\\\hline
 A&132&312\\
 B&231&213
 \end{array}
 \qquad
 132\ \sim_L\ 231\ \sim_R\ 213 .
\]
A left cell fixes $Q$ and a right cell fixes $P$. Each row meets
each column once. The two diagonal words share neither coordinate,
so their equivalence distance is exactly two.
\end{example}

For positive equal weights the stronger Lusztig--Xi conclusion
uses a right equivalence for the second step
\cite{LusztigXi}, \cite[Theorem~4.1(c)]{GeckOrder}. The following
argument isolates the consequence of positivity alone.
\begin{proposition}[Equal parameters]\label{prop:positive-factor}
If the structure constants for multiplication by simple reflections in the $C^+$ basis have nonnegative Laurent coefficients, every two-sided comparison has a factorization in either order of the two sides. In particular this holds for positive equal parameters.
\end{proposition}
\begin{proof}
An elementary two-sided path from $y$ to $x$ specifies a sequence of left and right multiplication operators by simple KL elements whose product has a nonzero coefficient at $C_x$ when applied to $C_y$: no contribution can cancel. Left operators commute with right operators. Reorder the product so that all left operators act first and all right operators last. Some intermediate basis element contributes to the coefficient at $C_x$, giving a two-step comparison. The other reordering gives the other factorization. For equal parameters the required positivity is the Kazhdan--Lusztig positivity theorem \cite{EW}.
\end{proof}

\section{Parabolic generation and wall pasting}\label{sec:recursive-paths}

\begin{proposition}[Parabolic lifting]\label{prop:parabolic-Q}
Let $W$ be a finite Coxeter group with positive integral weights. Suppose $W_I$ is standard parabolic, $M\mathrel{\mathscr Q_{W_I}}N$, $F$ occurs in $\operatorname{Ind}_{W_I}^W M$, and $N\rightsquigarrow_L E$. Then $F\mathrel{\mathscr Q_W}E$.
\end{proposition}
\begin{proof}
Choose $u\leL^I v$ in parabolic cells carrying $M,N$. By \cite[Theorem~3.6]{GeckRelative} choose $x\in X_I\Gamma_u$ and $z\in X_I\Gamma_v$ in cells carrying $F,E$, respectively. Length-additive multiplication gives $x\leL u\leL v$ and $z\leL v$. By \cite[Lemma~3.3]{GeckOrder}, $v\sim_{LR}z$. Rigidity gives $z\sim_L v$; thus $x\leL z$, proving the claim. The sign-reversed statement follows by multiplication by the longest element.
\end{proof}

For the rest of this section take positive integral weights in type $B$. Define a relation $\mathscr P_n$ recursively: start with equality at rank zero, include equality in each rank, and generate single comparisons by the Pieri induction rule of the preliminaries with $M\mathrel{\mathscr P_k}N$ in place of $M\preceq_L N$; include their sign reversals, without taking transitive closure at rank $n$. Then
\[
 \mathscr P_n^*=\preceq_L,\qquad
 \mathscr P_n\subseteq\mathscr Q_{B_n}
\]
For the first assertion, use induction on rank: a lower-rank path from $M$ to $N$ can be lifted by choosing truncated constituents for each intermediate vertex, beginning with the ordinary constituent of the first vertex and ending with the prescribed truncated constituent of the last. Every lifted edge is a defining edge; if the lower-rank path is trivial use one edge. The second assertion follows from Proposition~\ref{prop:parabolic-Q} and the product rule for cell characters and preorders. This separates the one-step relation from its closure.

\begin{corollary}\label{cor:open-bound}
For positive integral weights with $r<b/a<r+1$,
\[
 D(B_n,L)\le 2n(n-1)+(2r+1)n+2 .
\]
\end{corollary}
\begin{proof}
The largest-entry rule of Section~\ref{subsec:combinatorial-inputs} is constant on the open chamber, since within it no entry in one row can cross an entry in the other. Use the representative $a=2,b=2r+1$ to measure the $a$-values on irreducibles. Symbols have no ties between rows, so distinct irreducibles are in distinct families. By \cite[Theorem~9.1 and Corollary~9.2]{GISymbol}, a shortest nontrivial $\mathscr P_n$ path strictly decreases the integral $a$-value in the upward direction. Its length is at most $\mathbf a_L(\sgn)=2n(n-1)+(2r+1)n$ (the sign value is the largest $a$-value). Apply the inclusion into $\mathscr Q$ and Corollary~\ref{cor:distance-bounds}.
\end{proof}

\begin{lemma}[Pieri truncation]\label{lem:wall-trunc}
Fix a source bipartition of size $k$ and a sign factor of size $l>0$. The truncated constituents are exactly those obtained by increasing the $l$ largest entries of the combined symbol by $a$, respecting the two rows and permitting choices at the cutoff when entries tie.
\end{lemma}
\begin{proof}
For integral parameters this is
\cite[\S22.15 and Lemma~22.17, revised edition]{LusztigBook},
with the symmetric-group factor of size $l$ and the type $B$ factor
of rank $k$. The two symbols in the tied case correspond to the
two choices at the cutoff.
\end{proof}

\begin{theorem}[Wall pasting]\label{thm:wall-paste}
Let $\preceq_0$ denote the recursive order at $b/a=r$, for an integer $r\ge1$, and let $\preceq_-,\preceq_+$ be the recursive orders on the open chambers $r-1<b/a<r$ and $r<b/a<r+1$. Then
\[
 \preceq_0=(\preceq_-\ \cup\ \preceq_+)^*.
\]
The equality holds for the preorders themselves.
\end{theorem}
\begin{proof}
We give a direct proof using truncated induction. For the symbol
description at a fixed integral ratio see
\cite[Theorem~2.13]{GuilhotJacon}, and for the semicontinuity
question on cell partitions see \cite{BonnafeSemi}.
At a fixed rank, choose sufficiently many trailing zero parts in the two rows. After dividing entries by $a$ and subtracting a common $N$, the relevant entries are $\alpha_i-i+b/a$ and $\beta_j-j$; the extra entries from unequal row lengths are below the cutoff in Lemma~\ref{lem:wall-trunc}. On an open chamber the ordering of these entries is constant. At the wall the only ties are across rows and each value occurs at most twice. All truncation choices coincide on both sides unless the cutoff splits a tie. In that case its two possible choices are exactly the two limiting choices, as increasing $b/a$ favors the first row. Thus the wall set of truncated constituents is the union of the sets on the two sides.

Proceed by induction on rank. The preceding observation and the recursive rule imply that each neighboring order is contained in the wall order. Conversely, consider a wall generating comparison from an ordinary constituent of $M$ to a truncated constituent $E$ of $N$, where $M\preceq_0N$ in lower rank. By induction join $M$ to $N$ by a path in the two neighboring lower-rank orders. Lift each edge using truncation in its own chamber, starting at the prescribed ordinary constituent; choose any truncated constituent for each new vertex. This yields a path in the two neighboring orders at rank $n$. At the last vertex, $E$ is a truncated constituent of $N$ in at least one of the two chambers. In that chamber the last chosen constituent, being an ordinary constituent of the same source, is below $E$. This completes the path, including when the lower-rank path is trivial. Apply sign reversal to handle sign-reversed generators. Taking the reflexive transitive closure gives the result.
\end{proof}

\begin{example}
For the sign character of $\mathfrak S_2$ induced to $B_2$,
write $\theta=b/a$. Subtract $N$ from the empty symbol after
division by $a$. Its largest entry is $\theta-1$. At the next
position the entries $\theta-2$ and $-1$ compete.
\[
\begin{array}{ccl}
\toprule
\text{Range}&\text{Second entry}&\text{Truncated labels}\\
\midrule
0<\theta<1&-1&((1),(1))\\
\theta=1&\theta-2=-1&((1),(1)),\ ((1,1),\varnothing)\\
1<\theta<2&\theta-2&((1,1),\varnothing)\\
\bottomrule
\end{array}
\]
Thus the wall retains both ways to resolve the tie.
\end{example}

\section{Exact alternating lengths in asymptotic type B}\label{sec:asymptotic-diameter}
Throughout this section $b>(n-1)a>0$ and $n\ge2$. All cell and order identifications used here are the established asymptotic results recalled in the preliminaries.

\begin{lemma}[Fixed number of negative letters]\label{lem:same-q}
If $x\leLR y$ and $q(x)=q(y)$, there is a two-step factorization in either order of the sides.
\end{lemma}
\begin{proof}
Write $q=q(x)$ and use the normal forms from Section~\ref{subsec:combinatorial-inputs}. Since $\sigma_x\leLR^{J_q}\sigma_y$, Proposition~\ref{prop:positive-factor} for the equal-parameter subgroup $J_q$ gives $\sigma_x\leR^{J_q}\tau\leL^{J_q}\sigma_y$ for some $\tau\in J_q$. Put $z=\alpha_x a_q\tau\beta_y^{-1}$. The relative cell theorem gives $x\leR z\leL y$. Interchange the sides by inversion to obtain the other order.
\end{proof}

\begin{lemma}[Single-box transfers]\label{lem:transfer}
Suppose $(\lambda,\mu)$ is obtained from $(\alpha,\beta)$ by removing a corner box from $\alpha$ and adding a corner box to $\beta$. There is a left comparison from an element of the upper cell $(\alpha,\beta)$ down to an element of the lower cell $(\lambda,\mu)$, and likewise a right comparison. If the upper cell has no negative letters, its endpoint may be prescribed arbitrarily; if the lower cell has only negative letters, its endpoint may be prescribed arbitrarily.
\end{lemma}
\begin{proof}
For ordinary insertion \cite{Sagan,vanLeeuwen}, any removable corner of a partition can be realized as the removed box when the smallest letter is deleted from a word of that shape. Indeed, start with a standard insertion tableau of the smaller shape and use reverse jeu de taquin from the corner to the northwest corner to insert the new smallest entry; ordinary inverse Robinson--Schensted supplies a word. Deletion of its smallest letter then gives the indicated smaller shape.

Choose a positive word of shape $\alpha$ whose smallest letter is $1$ and whose deletion gives shape $\lambda$. Choose a second word of shape $\mu^\top$, also with smallest letter $1$, whose deletion gives shape $\beta^\top$. Relabel the other letters of these two words by disjoint subsets of $\{2,\ldots,n\}$ preserving their orders. Interleave the words with their common $1$ identified, retaining the positive signs of the first word and making the entries of the second other than $1$ negative. Such an interleaving exists by independently interleaving the two portions before and after $1$. The resulting signed permutation $u$ has label $(\alpha,\beta)$. Left multiplication by $t$ changes precisely the sign of the value $1$; the two subwords of $tu$ now have shapes $\lambda,\mu^\top$. Since $1$ occurs positively in $u$, $\ell(tu)=\ell(u)+1$, and $tu\leL u$. Inversion gives the right comparison.

If the upper cell has no negative letters, the deletion corner can be prescribed by choosing its insertion tableau while keeping its recording tableau equal to that of the given endpoint. The resulting $u$ is left equivalent to that endpoint, so the comparison extends to it without an extra step. If the lower cell has only negative letters, choose the insertion tableau of its negative absolute-value word so that deletion of $1$ gives the required corner and keep its recording tableau fixed. Changing that sign back gives the required upper shape, and left equivalence again permits the prescribed endpoint. Inversion proves the right-sided endpoint assertions.
\end{proof}

\begin{lemma}[A decomposition of dominance]\label{lem:dom-decomp}
Suppose $(\lambda,\mu)\unlhd(\alpha,\beta)$ and $d=|\alpha|-|\lambda|=|\mu|-|\beta|\ge0$. Set $\nu=(\lambda,1^d)$ and $\rho=(\beta_1+d,\beta_2,\ldots)$ (if $\beta$ is empty take $\rho=(d)$, omitting zero parts). Then
\[
 (\lambda,\mu)\unlhd(\lambda,\rho)
 \unlhd(\nu,\beta)\unlhd(\alpha,\beta),
\]
and the middle comparison can be realized by exactly $d$ single-box transfers.
\end{lemma}
\begin{proof}
For indices up to the number of rows of $\lambda$, the partial-sum inequality for $\nu$ and $\alpha$ follows from \eqref{eq:asymdom}. For larger indices, the first rows of $\alpha$ already contain at least $|\lambda|$ boxes, and each further nonempty row contributes at least one. Once the rows of $\alpha$ are exhausted the inequality follows from $|\alpha|=|\nu|$. Thus $\nu\unlhd\alpha$ as partitions of equal size. The second set of inequalities in \eqref{eq:asymdom} gives $\mu\unlhd\rho$. Remove the $d$ added boxes of $\nu$ from the bottom, adding them successively to the first row of the second component. This gives the middle comparison by transfers.
\end{proof}

\begin{theorem}[Upper bound]\label{thm:asym-upper}
If $x\leLR y$ and $d=q(x)-q(y)$, then $d_{LR}(x,y)\le\min\{n,d+2\}$.
\end{theorem}
\begin{proof}
For $d=0$ use Lemma~\ref{lem:same-q}. For $d>0$, use the labels of $x,y$ in Lemma~\ref{lem:dom-decomp}. Realize the $d$ middle transfers on alternating sides by Lemma~\ref{lem:transfer}. Within an intermediate shape the signed insertion bijection permits arbitrary independent choice of recording and insertion bitableaux of that shape. Therefore the endpoint cells of consecutive transfers, one left and one right, have a common element, so the two transfers can be joined without any extra comparison. The same-number comparisons at the beginning and end each require at most two comparisons by Lemma~\ref{lem:same-q}. Choose their orders so that one comparison at each end merges with a transfer. This gives at most $d+2$ comparisons.

If $d=n-1$ or $n$, the positive diagram of the lower label is contained in the upper positive diagram and the upper negative diagram is contained in the lower negative diagram: in these cases the smaller positive diagram and the smaller negative diagram are empty or consist of a single box. Thus there is a direct sequence of $d$ transfers, without the two fixed-number comparisons. At an all-positive upper endpoint or an all-negative lower endpoint Lemma~\ref{lem:transfer} matches a prescribed element. At any remaining endpoint one extra cell equivalence suffices, by the independence of recording and insertion bitableaux. There is at most one remaining endpoint for $d=n-1$ and none for $d=n$. Hence the bound is $n$ in both cases.
\end{proof}

We next prove sharpness by a single family of intervals. Put
\[
 Y_n=(n,n-1,\ldots,1),\qquad X_n=(-n,-(n-1),\ldots,-1).
\]
Recall Howse's set $\mathcal Z_n$ from Section~\ref{subsec:combinatorial-inputs}: its signed permutations have both the positive subword and the absolute-value negative subword decreasing. Each $z\in\mathcal Z_n$ is specified by a pair $(A(z),B(z))$ of equally large subsets of $\{1,\ldots,n\}$: the positions of negative letters and their absolute values. The remaining positive letters and the negative absolute values are assigned in decreasing order to their respective positions. Thus $\mathcal Z_n$ is the disjoint union of the shape fibres with labels
\[
 E_q=((1^{n-q}),(q))\qquad(0\le q\le n).
\]
In particular $E_0$ and $E_n$ are the labels of $Y_n$ and $X_n$, respectively.

\begin{lemma}[The sharpness interval]\label{lem:sharp-interval}
The interval $X_n\leLR z\leLR Y_n$ is exactly $\mathcal Z_n$. Within this interval each one-sided downward comparison increases $q$ by at most one. If $x\leL y$ increases $q$ by one, then $A(x)=A(y)\cup\{n\}$ and $n\notin A(y)$; the right-sided assertion uses $B$ instead of $A$.
\end{lemma}
\begin{proof}
By \eqref{eq:asymdom}, a label $(\lambda,\mu)$ below $((1^n),\varnothing)$ must have $\lambda$ a column. A label above $(\varnothing,(n))$ must satisfy $|\lambda|+\mu_1\ge n$, so $\mu$ is a row. Conversely these labels form a chain between the endpoints under \eqref{eq:asymdom}. Hence the interval is exactly the asserted union of fibres.

For $z\in\mathcal Z_n$, the adjacent-position reflection $s_i$ is a right descent exactly when $i\notin A(z)$, for $1\le i<n$: a positive entry is greater than its successor, whether the successor is positive or negative, whereas a negative entry is smaller than its successor. If $x\leL y$, descent inclusion implies $A(x)\cap[1,n-1]\subseteq A(y)\cap[1,n-1]$. Thus $q(x)-q(y)\le1$, and equality forces precisely the stated change. Inversion preserves $\mathcal Z_n$ and interchanges $A$ and $B$, proving the other assertion.
\end{proof}

\begin{theorem}[Sharp asymptotic diameters]\label{thm:asym-sharp}
For $b>(n-1)a>0$ and $n\ge2$,
\[
 D_d(B_n,L)=\min\{n,d+2\}\quad(0\le d\le n),
 \qquad D(B_n,L)=n.
\]
\end{theorem}
\begin{proof}
Every downward path between comparable elements of $\mathcal Z_n$ remains in the interval of Lemma~\ref{lem:sharp-interval}. Along such a path $q$ is nondecreasing and increases by at most one per comparison. For $1\le d\le n-2$, choose $y$ with $A(y)=B(y)=\{n\}$, and $x$ with $A(x)=B(x)=\{1,\ldots,d+1\}$. Their labels are comparable by \eqref{eq:asymdom}. The first comparison cannot increase $q$, since both subsets of $y$ contain $n$; the last comparison cannot increase $q$, since neither subset of $x$ contains $n$. Hence at least $d+2$ comparisons are required. For $d=0$, take $x,y$ given by the pairs of identical subsets $\{1\},\{n\}$, respectively. They lie in the same shape but neither one-sided comparison is possible by descent inclusion. For $d=n-1$, use $y=Y_n$ and $A(x)=B(x)=\{1,\ldots,n-1\}$; the last comparison cannot increase $q$. This forces at least $n$ comparisons. Finally the pair $X_n,Y_n$ requires at least $n$ increases for $d=n$. The upper bound of Theorem~\ref{thm:asym-upper} is attained in all cases.
\end{proof}

\begin{example}
The maximal distances for prescribed differences in the number of negative letters are illustrated below; the entries are the values $D_d$ of Theorem~\ref{thm:asym-sharp}.
\[
\begin{array}{c|rrrrrr}
 n\backslash d&0&1&2&3&4&5\\\hline
 2&2&2&2&&&\\
 3&2&3&3&3&&\\
 4&2&3&4&4&4&\\
 5&2&3&4&5&5&5
\end{array}
\]
Already the pair $X_3,Y_3$ requires three comparisons, and the extreme pair in general requires $n$. Thus there is no uniform bound independent of rank even among finite groups of type $B$.
\end{example}

\section{Cell-incidence diameters at integral walls}\label{sec:wall-diameter}
In this section take positive integral weights with $b=ra$, $1\le r<n$. We use the identification of constructible characters with left-cell characters and the correspondence of two-sided cells with families, recalled in Section~\ref{subsec:combinatorial-inputs}. By \eqref{eq:rigid-cell}, equivalence distance and alternating length agree within a two-sided cell.

For the admissible involutions and their supports see
\cite[\S\S22.19--22.24]{LusztigBook}. Lemma~22.22 there treats
a graph on subsets of singles. We will instead count edges on
the set of matchings.
Fix a family, with $2k+r$ singles in its symbol. Its constructible-character supports are indexed by the noncrossing admissible matchings of these ordered singles. Let the overlap graph have the matchings as vertices, two being adjacent when their supports have a common irreducible. Each vertex also has a loop, corresponding to the nonempty support of its character.

\begin{lemma}[Overlap of matchings]\label{lem:matching-overlap}
Two matchings with at least $r-1$ common unmatched singles have a common supported irreducible. The overlap graph has diameter at most $r$.
\end{lemma}
\begin{proof}
Identify the singles with $1,\ldots,2k+r$ and superimpose the two matchings, keeping both copies of a common edge. The union decomposes into even cycles, alternating paths, and isolated vertices. A common supported irreducible is a choice of one color class on each nontrivial component that avoids all unmatched vertices in both matchings. If the unmatched sets coincide, all nontrivial components are even cycles and the choice is possible. If exactly $r-1$ unmatched vertices are common, there are only two remaining unmatched vertices, one in each matching, joined by a path of even length. Its endpoints have the same color, and the other color class avoids both. This proves the overlap assertion.

Write the unmatched positions of any matching as
\[
 f_i=i+2p_i\quad(1\le i\le r),\qquad
 0\le p_1\le\cdots\le p_r\le k.
\]
Indeed, the gaps before, between and after the unmatched vertices have even lengths, since no arc may contain an unmatched vertex. Conversely every such sequence of positions is realizable by adjacent pairs in each gap. To transform one unmatched sequence into another, lower the coordinates that must decrease from left to right, then raise those that must increase from right to left. Each intermediate sequence remains nondecreasing. At most $r$ coordinates change and consecutive matchings may be chosen with at least $r-1$ common unmatched vertices. At the endpoints choose the original matchings. If the unmatched sets already coincide the vertices are adjacent. Since $r\ge1$, this proves the bound.
\end{proof}

\begin{theorem}[Equivalence diameter at a positive integral wall]\label{thm:wall-diam}
For $b=ra$ with $1\le r<n$, the maximum of the equivalence diameters of two-sided cells in $B_n$ is exactly $r+1$. In particular $D(B_n,L)\ge r+1$.
\end{theorem}
\begin{proof}
In a fixed two-sided cell, consider the bipartite graph whose vertices are left and right cells and whose edges indicate nonempty intersection. Each vertex has the matching type of its constructible character, labelling right cells via inversion. By Proposition~\ref{prop:intersection}, vertices of opposite sides meet if and only if their character supports overlap. Every matching occurs on each side, by \cite[Proposition~6.3]{GeckConstructible}, its erratum \cite{GeckConstructibleErratum}, the family correspondence of Section~\ref{subsec:combinatorial-inputs} and inversion.

Given elements $x,y$ in the cell, start at either side's cell containing $x$. Choose the side at $y$ according to the parity of $r$. Lemma~\ref{lem:matching-overlap} joins the two matching types by a path of length at most $r$; repeated types may be inserted to make its length exactly $r$. Lift this path to alternate left and right cells, taking the specified cells at the endpoints. Choose an element at each consecutive intersection. This gives an equivalence path from $x$ to $y$ of length at most $r+1$.

For sharpness, divide the symbol entries by $a$ and take row lengths $r+1$ and $1$, with combined multiset
\[
 Z=\{0,1,\ldots,r,n\}.
\]
Its size above the empty symbol is $n$ (the difference of the sums of the entries), and $n\ge r+1$ makes all entries distinct. It determines a family of rank $n$: each of its $r+2$ labels is specified by the one single in the shorter row, and the remaining entries determine a partition in the first row. Since $k=1$, the admissible matchings consist of a single adjacent pair; number them $1,\ldots,r+1$ in order. Their supports are $\{E_i,E_{i+1}\}$, where $E_i$ denotes the label specified by the $i$th single. Hence the overlap graph, after removing loops, is a path with $r+1$ vertices. Choose a left cell $\Gamma_i$ for each of the two endpoint types $i=1,r+1$ and choose elements of $\Gamma_i\cap\Gamma_i^{-1}$, which are nonempty by Proposition~\ref{prop:intersection}. Every left or right cell containing such an element has its prescribed endpoint type. For any equivalence path between them of length $h$, its sequence of $h$ shared cell types begins at $1$ and ends at $r+1$; consecutive types overlap. Therefore $h-1\ge r$. This proves sharpness. By \eqref{eq:rigid-cell}, a preorder path between two elements of the same two-sided cell stays in that cell and every comparison is a cell equivalence. The asserted lower bound follows.
\end{proof}

\begin{example}
For $r=2$, take a family with the four singles $z_1<z_2<z_3<z_4$. Its three constructible-character supports are depicted by
\[
 \{E_1,E_2\}\ \longleftrightarrow\
 \{E_2,E_3\}\ \longleftrightarrow\
 \{E_3,E_4\}.
\]
The first and last supports are disjoint. Choosing elements in the two endpoint cells and their inverse cells forces equivalence distance three, whereas every pair in the family has distance at most three. For $r=1$ the uniform upper bound is two.
\end{example}

\subsection{The last wall}
The family of sharpness witnesses from the asymptotic range gives an especially transparent example at the last positive wall. Howse's analysis of this subset \cite[\S8, in particular Corollaries~8.9--8.10]{Howse} and the intermediate-cell classification of Howse--Pietraho \cite{HowsePietraho} are the relevant precedents. The additional conclusion here is the exact alternating distance of the extreme pair and the diameter, together with a coordinate-specialization argument for the cell identification.
For the adjacent-rank description of the cell equivalences on
the wall see \cite[Theorem~1.1(2)]{TangDomino}.

\begin{theorem}[The last-wall interval]\label{thm:last-wall}
Let $n\ge2$ and $b=(n-1)a>0$. The set $\mathcal Z_n$ of Lemma~\ref{lem:sharp-interval} is one two-sided cell. Its equivalence diameter is $n$, and $d_{LR}(X_n,Y_n)=n$ at the wall.
\end{theorem}
\begin{proof}
Normalize the wall to $a=1,b=n-1$, and compare it to the asymptotic deformation $L_N$ with $a_N=N,b_N=(n-1)N+1$. The labels $E_q$ of $\mathcal Z_n$ form exactly one wall family: using symbol row lengths $n$ and $1$, their combined multiset is $\{0,1,\ldots,n\}$, and each label is determined by the choice $q$ of the entry in the shorter row. Let $D_+$ be the principal recursive lower set of $E_0$ at the wall and let $D_-=D_+\setminus\{E_0,\ldots,E_n\}$. These are both lower sets, since the equivalence classes of the recursive order in type $B$ are the families \cite{GISymbol}. In the asymptotic deformation they remain lower sets by \eqref{eq:orderinclusion}, and by the known asymptotic order theorem their two coordinate index sets differ precisely by $\mathcal Z_n$. Proposition~\ref{thm:orderspec}, using Rouquier integrality, preserves both index sets. Thus $\mathcal Z_n$ is a union of entire wall two-sided cells with exactly these representation labels. Since the forward inclusion of the recursive order in the two-sided order puts the entire family in a single two-sided cell, it follows that $\mathcal Z_n$ is one cell.

Every downward path from $Y_n$ to $X_n$ stays in their common two-sided cell $\mathcal Z_n$. The parameter-independent descent calculation in Lemma~\ref{lem:sharp-interval}, together with the descent inclusion for one-sided comparisons at positive weights, shows that each step increases $q$ by at most one. This does not require monotonicity of $q$ at the wall. Since the total increase is $n$, any such path has length at least $n$.

Theorem~\ref{thm:wall-diam}, applied with $r=n-1$, bounds the equivalence diameter of this cell by $n$. Every equivalence path is a preorder path. Together with the preceding lower bound this gives
\[
 n\le d_{LR}(X_n,Y_n)\le d_{\sim}(X_n,Y_n)\le
 \operatorname{diam}_{\sim}(\mathcal Z_n)\le n,
\]
as required.
\end{proof}

\section{Obstructions to one-sided factorization}\label{sec:obstructions}
We use strictly positive weights in the three obstruction arguments.
At the end of the star lemma we give a comparison on the zero-weight axis.

\subsection{Descent obstructions and parabolic endpoints}
The stronger relation $x\leL z\sim_R y$ is generally more restrictive than $x\leL z\leR y$. In fact, if distinct simple reflections $t,s$ satisfy $t<_{LR}s$ (strict comparison of cells), then the pair $x=t,y=s$ has no such strong factorization. Indeed, if $t\leL z\sim_R s$, the support of $z$ (the simple reflections occurring in a reduced word) cannot contain $t$, since otherwise length-additive multiplication gives $z\leLR t$, a contradiction. Also $z\ne 1$, since $1$ is in a different right cell from $s$. Thus $z$ has a right descent distinct from $t$, contradicting $\mathcal R(z)\subseteq\mathcal R(t)=\{t\}$.

\begin{example}
In $B_2$ with $b>a>0$, the elementary KL multiplication formula
\[
 C_t C_s C_t=C_{tst}+(v^{b-a}+v^{a-b})C_t
\]
gives $t\leLR s$. The asymptotic label order makes the comparison strict, so the preceding obstruction applies. The two-step comparison $t\leL st\leR s$ nevertheless holds. Theorem~\ref{thm:asym-sharp} shows that the weak factorization itself fails in asymptotic rank at least three.
\end{example}

The following criterion requires only descent sets and is useful for more general endpoints. For standard parabolics $W_I,W_J$ write $w_I,w_J$ for their longest elements, and let $w_0$ be the longest element of the finite group $W$.

\begin{proposition}[Parabolic endpoint criterion]\label{prop:double-coset}
For strictly positive weights, put $y=w_I$ and $x=w_Jw_0$ (in type $B$ this is also $w_0w_J$). A factorization $x\leR z\leL y$ exists if and only if some double coset $W_J dW_I$, with $d$ its minimum-length representative, has $W_J\cap dW_Id^{-1}=\{1\}$. The number of such intermediate elements is
\[
 \left\langle\operatorname{Ind}_{W_I}^W\sgn_I,
                     \operatorname{Ind}_{W_J}^W\unit_J\right\rangle_W.
\]
Here $\sgn_I$ is the sign character of $W_I$ and $\unit_J$ the trivial character of $W_J$.
\end{proposition}
\begin{proof}
The condition $z\leL w_I$ is equivalent to $I\subseteq\mathcal R(z)$: necessity is descent inclusion, and sufficiency follows by writing $z$ with right parabolic component $w_I$. Right multiplication by the longest element reverses the right preorder, so $w_Jw_0\leR z$ is equivalent to $zw_0\leR w_J$. Since $\mathcal L(zw_0)=S\setminus\mathcal L(z)$, this is equivalent to $J\cap\mathcal L(z)=\varnothing$. Thus $z$ must be longest in its coset $zW_I$ and shortest in its coset $W_Jz$. The representatives satisfying the latter condition in a double coset with minimum $d$ have the form $dv$ with $v\in W_I$ minimal in $W_Kv$ for the parabolic intersection $W_K=d^{-1}W_Jd\cap W_I$. Exactly one of these can have right parabolic component $w_I$, namely $dw_I$, and it is left-minimal precisely when the intersection is trivial. This proves the criterion and counts one intermediate element per such double coset. Mackey decomposition and Frobenius reciprocity \cite{Mackey,Serre} give the displayed inner product: a nontrivial parabolic intersection contains a reflection, on which the restricted sign and trivial characters differ. The trivial intersections contribute one each.
\end{proof}

\begin{example}
For type $B$, write the two parabolics as products of one signed permutation block (possibly of size zero) and ordinary symmetric-group blocks. Proposition~\ref{prop:double-coset} has an equivalent matrix formulation: the block-intersection counts $m_{ij}$ must have the prescribed row and column sums, with $m_{00}=0$, $m_{0j},m_{i0}\le1$ for positive indices, and $m_{ij}\le2$ for $i,j>0$. Indeed a shared coordinate in the two signed blocks gives a common sign change, and two shared coordinates between a signed and an ordinary block give a common reflection. Between ordinary blocks, shared coordinates of the same relative sign give a common transposition whenever there are at least two. Conversely, assign opposite relative signs to the two coordinates in each ordinary intersection of size two. These choices yield a signed permutation with trivial intersection of the two parabolics, since any common permutation must preserve the blocks and their relative-sign classes, and no common sign change is possible. For $W_I=W_J=\mathfrak S_n$, the matrix has just one nonzero entry, so the criterion excludes a two-step factorization for $n\ge3$.
\end{example}

\subsection{A rank-three obstruction for the range of larger short-root weights}
The following local argument gives a uniform obstruction even when the parameters are not asymptotic. We first record a parabolic star property in the form we need.

\begin{lemma}\label{lem:star-preorder}
Assume the weights are strictly positive. Let $g,h$ be simple reflections with $m(g,h)=3$, and let $D_g$ consist of elements with right descent $g$ but not $h$. On $D_g$ define the right star operation by $w^*\in\{wg,wh\}$, the unique element with right descent $h$ but not $g$. If $x,y\in D_g$ and $x\leL y$, then $x^*\leL y^*$.
\end{lemma}
\begin{proof}
In the rank-two parabolic the two left-cell modules have respective bases indexed by $\{g,hg\}$ and $\{gh,h\}$. Right multiplication by $C_h$, modulo the longest-element ideal, gives a based left-module isomorphism: the images of $C_g,C_{hg}$ are $C_{gh},C_h$ respectively. Here $L(g)=L(h)$ since the braid length is odd.
By \cite[Theorem~3.6 and Proposition~3.9, arXiv v2]{GeckRelative},
induction carries this based isomorphism to the bijection
$xu\mapsto xu^*$ for minimal representatives $x$ of the cosets
in $W/W_{\{g,h\}}$. This is the right star bijection
from $D_g$ to $D_h$ and it preserves the left action coefficients.
Descent inclusion ensures that every elementary left comparison in a path from $x$ to $y$ with endpoints in $D_g$ stays in $D_g$. Its coefficients therefore survive in the induced cell subquotient, and their images give the asserted comparison.
\end{proof}

The positivity hypothesis matters. Take $B_3$ with $a=0<b$
and $(g,h)=(s_1,s_2)$. The right star is still defined on words
by the descent tests. Two elements of $D_g$ give
\[
\begin{array}{c|c|c|c}
 w & \mathcal N(w) & w^* & \mathcal N(w^*)\\\hline
 (3,-2,1) &\{2\}&(-2,3,1)&\{1\}\\
 (1,-2,3) &\{2\}&(1,3,-2)&\{3\}.
\end{array}
\]
Thus the two words are left equivalent, but their images are
incomparable by the zero-weight formula in Section~\ref{sec:prelim}.

\begin{theorem}\label{thm:bigger-b}
For $n\ge3$ and $b>a>0$, the two-step factorization property fails in $B_n$. In particular $D(B_n,L)\ge3$ throughout this range.
\end{theorem}
\begin{proof}
Write $s=s_1$, $u=s_2$, and use the rank-three parabolic on $t,s,u$. Set
\[
 X=sus=(3,2,1,4,\ldots,n),\qquad
 Y=tst=(-2,-1,3,4,\ldots,n).
\]
Both are involutions. We show $Y\leLR X$ when $b\ge2a$ and $X\leLR Y$ when $a<b\le2a$, and rule out either two-step factorization in the indicated direction.

Here are the required rank-three identities, with $C_w=C_w^+$ as in the preliminaries. Put $k=v^{b-a}+v^{a-b}$ and set $m=v^{b-2a}+v^{2a-b}$ if $b\ne2a$, and $m=1$ if $b=2a$. For $b\ge2a$,
\begin{align*}
 C_{tsusts}C_t&=C_{tstusts}+k(C_{tsust}+C_{tusts})-mC_{tust},\\
 C_{tstus}C_t&=C_{tstust}+k(C_{tsts}+C_{tstu})-mC_{tst}.
\end{align*}
For $a<b\le2a$,
\begin{align*}
 C_{tsusts}C_u&=C_{tsustsu}+C_{tsust}+mC_{tsus},\\
 C_{susts}C_u&=C_{sustsu}+C_{sust}+mC_{sus}.
\end{align*}
For completeness, the triangular derivation is given in the table below. For each reduced word $w=w'g$ written with its actual multiplication prefix, the listed correction is $C_{w'}C_g-C_w$. In particular, the word $tsustst$ represents the same group element as $tstusts$, but its last generator in this calculation is $t$. Write $m_+=m$ for $b\ge2a$ and $m_+=0$ otherwise.
\[
\begin{array}{c|l}
 w &\text{correction}\\\hline
 ts,tu,su,tsu,tus &0\\
 tst&kC_t\\
 sus&C_s\\
 tsus&C_{ts}\\
 tust&kC_{tu}\\
 tsust&m_+C_{tu}\\
 tsusts,tstu,tstus,sust,susts,tusts,tsts&0\\\hline
 tsustst\ (b\ge2a)&k(C_{tsust}+C_{tusts})-mC_{tust}\\
 tstust\ (b\ge2a)&k(C_{tsts}+C_{tstu})-mC_{tst}\\
 tsustsu\ (b\le2a)&C_{tsust}+mC_{tsus}\\
 sustsu\ (b\le2a)&C_{sust}+mC_{sus}
\end{array}
\]
To verify the table, expand the preceding rows in order, starting with $C_g=T_g+v^{-L(g)}$, and use
\[
 T_w C_g=
 \begin{cases}
 T_{wg}+v^{-L(g)}T_w,&wg>w,\\
 T_{wg}+v^{L(g)}T_w,&wg<w .
 \end{cases}
\]
After subtracting each listed correction the leading term is $T_w$; the nonleading exponents are bounded above by $\max\{-a,a-b,b-2a\}$ for $a<b<2a$, by $\max\{-a,2a-b\}$ for $b>2a$, and by $-a$ at $b=2a$ (combine the equal monomials at the wall). These bounds follow directly by collecting the monomials in the displayed recursion. Each bound is strictly negative in its stated range, and all corrections are bar-invariant. The defining triangularity of the KL basis proves the identities.

In the first range the identities and length-additive multiplication give the path
\[
 Y\leL stust\leL tust\leR tsusts
       \leR tsust\leR tsus\leL X .
\]
In the second range they give
\[
 X\leL stsus\leL tsus\leR tsusts
       \leR tsust\leR tust\leL Y ,
\]
where $tsust=tustu$. Parabolic KL multiplication and inversion justify the same paths in $B_n$.

Suppose first that $b\ge2a$ and $Y\leL z\leR X$. Since $\mathcal R(Y)=\{t\}$, the word of $z$ is increasing. Since $\mathcal L(X)=\{s_1,s_2\}$, its inverse satisfies $z^{-1}(1)>z^{-1}(2)>z^{-1}(3)$. Among these three values at least two have the same sign. In the inverse of an increasing signed word, the entries of the same sign occur in increasing order of their positive indices, a contradiction.

Now suppose $a<b\le2a$ and $X\leL z\leR Y$. Project the left comparison to the right parabolic component in $B_2=\langle t,s\rangle$, and the right comparison to the left component in the same parabolic. The rank-two unequal-parameter order \cite[\S8.8]{LusztigBook} has $\{w:s\leL^{B_2}w\}=\{1,s\}$ and $\{w:w\leR^{B_2}tst\}=\{tst,tsts\}$. The first condition implies $z_1,z_2>0$, while the second implies that the values $1,2$ both occur negatively. For $n=3$ this is impossible. For $n\ge4$, descent inclusion gives $z_3<z_4<\cdots<z_n$, so $z_3,z_4<0$. Both $X,z$ have right descent $s_2$ but not $s_3$. Apply Lemma~\ref{lem:star-preorder} with $g=s_2,h=s_3$. It gives
\[
 X^*=(3,2,4,1,5,\ldots,n)\leL
 z^*=(z_1,z_3,z_2,z_4,\ldots,z_n).
\]
The right $B_2$ component of $X^*$ is again $s$, whereas the second entry of $z^*$ is negative, contradicting the same rank-two projection condition. Since $X,Y$ are involutions, inversion rules out the other order of two comparisons in both cases.
\end{proof}

\subsection{A quasisplit obstruction in rank six}
We now give a small-parameter obstruction, independent of Tang's general finite-type results. Put $W=B_6$ and $(a,b)=(2,1)$.

\begin{theorem}\label{thm:quasisplit-obstruction}
The involutions
\[
 x=(1,-2,4,3,-6,-5),\qquad
 y=(1,-2,-5,-4,-3,6)
\]
satisfy $x\leLR y$, but neither $x\leL z\leR y$ nor $x\leR z\leL y$ holds for any $z$. In particular $D(B_6,L)\ge3$.
\end{theorem}
\begin{proof}
Let $\lambda_j(w)$ be the shape of the rank-zero recording subtableau containing the first $j$ dominoes, equivalently the ordinary insertion shape of the folded prefix from Section~\ref{subsec:combinatorial-inputs} by \cite[Theorems~3.3 and 3.14]{BGIL}. The shapes for the two elements are as follows.
\[
\begin{array}{c|cc}
 j&\lambda_j(x)&\lambda_j(y)\\\hline
 1&(2)&(2)\\
 2&(2,1,1)&(2,1,1)\\
 3&(4,1,1)&(2,1,1,1,1)\\
 4&(4,3,1)&(2,2,2,1,1)\\
 5&(4,3,1,1,1)&(3,3,2,1,1)\\
 6&(4,3,2,2,1)&(5,3,2,1,1)
\end{array}
\]
These follow by ordinary row insertion in the folded words. With beta-set length five the full shapes have beta sets $\{8,6,4,3,1\}$ and $\{9,6,4,2,1\}$, respectively. The corresponding two-quotient labels in the $C^-$ convention are
\[
 F=((2,2,2),\varnothing),\qquad E=((1,1,1),(3)).
\]

First we prove $F\preceq_L E$ using the recursive induction rule, not domino dominance. At rank two put
\[
 A=((1,1),\varnothing),\quad B=((1),(1)),\quad
 C=(\varnothing,(2)).
\]
Induction of the sign of $\mathfrak S_2$ has ordinary constituent $A$ and truncated constituent $B$, of $a$-value $2$, so $A\preceq_L B$. Sign reversal gives $B\preceq_L C$, and $\mathbf a_L(C)=1$. From $A\preceq_L C$, induction with the sign of $\mathfrak S_3$ gives at rank five
\[
 ((2,2),(1))\preceq_L ((1,1),(3)),
\]
since the right constituent has $a$-value $7=1+6$. Sign reversal now gives
\[
 ((1,1,1),(2))\preceq_L ((1),(2,2)).
\]
Induction with the sign of $\mathfrak S_1$ gives $E\preceq_L ((1),(3,2))$, since the $a$-values of the right source and right constituent both equal $12$. As $E^\varepsilon=E$, sign reversal yields $K\preceq_L E$, where $K=((2,2,1),(1))$. Finally, both $F$ and $K$ are ordinary constituents of the induction of $((1,1,1),\varnothing)$ with the sign of $\mathfrak S_3$, and $K$ is truncated: its $a$-value is $16=10+6$. All the stated values follow from \eqref{eq:symbol-a}. Thus $F\preceq_L K\preceq_L E$, and Geck's forward inclusion of the recursive order into the two-sided preorder proves $x\leLR y$.

Suppose $x\leL z\leR y$. Folding gives full-shape dominance, while the prefix conditions give
\[
 \lambda_4(z)\unrhd(4,3,1),\qquad
 \lambda_5(z^{-1})\unlhd(3,3,2,1,1).
\]
Here $\unrhd$ is reverse dominance. Moreover $s_5\notin\mathcal R(z)$, because $x_5=-6<x_6=-5$. Let $\lambda=\lambda_6(z)=\lambda_6(z^{-1})$. The full-shape interval between $(4,3,2,2,1)$ and $(5,3,2,1,1)$ consists of the following five partitions:
\[
 (4,3,2,2,1),\ (4,3,3,1,1),\ (4,4,2,1,1),\
 (5,3,2,1,1),\ (5,2,2,2,1).
\]
The last has nonempty $2$-core $(3,2,1)$ and is impossible. For the first two shapes, every removable domino leaves first row length four, contradicting the bound on $\lambda_5(z^{-1})$. The remaining possibilities are recorded in the following table; the requirement on $\lambda_4(z)$ forces both of the indicated intermediate shapes.
\[
\begin{array}{c|c|c}
 \lambda_6(z)&\lambda_5(z)&\lambda_4(z)\\\hline
 (4,4,2,1,1)&(4,4,2)&(4,4)\\
 (5,3,2,1,1)&(5,3,2)&(5,3)
\end{array}
\]
Indeed, for $(4,4,2,1,1)$ the other domino removals give $(4,2,2,1,1)$ and $(3,3,2,1,1)$, whose first two rows have total less than seven. For $(5,3,2,1,1)$ the other removal gives $(3,3,2,1,1)$, again impossible. Removing one more domino while keeping the first two rows of total at least seven gives the last column of the table.

In both rows of the table domino $5$ occupies the two boxes of the third row, while domino $6$ occupies the first boxes of rows four and five. Thus domino $6$ is entirely below domino $5$ in the recording tableau. The domino descent rule forces $s_5\in\mathcal R(z)$, a contradiction. Inversion interchanges left and right preorders; since $x,y$ are involutions, the other order of factorization is also impossible.
\end{proof}

\begin{example}
The quasisplit obstruction shows that the two-step property can fail even when the short-root parameter is smaller than the other parameter. Theorem~\ref{thm:quasisplit-obstruction} is a lower bound on the full diameter at these parameters, not an assertion of its exact value.
\end{example}

\section*{Disclosure}
The author used OpenAI ChatGPT and Codex for literature searches,
proof drafting and editorial assistance and takes responsibility
for the mathematical content and the final text.

\end{document}